\documentclass[11pt]{article}
\usepackage[a4paper,left=25mm,right=25mm,top=2cm,bottom=2cm]{geometry}
\usepackage[T1]{fontenc}
\usepackage{lmodern}
\usepackage{xcolor,microtype,mathtools,amssymb,amsthm,mathrsfs}
\usepackage{xurl}
\usepackage{enumitem}
\setlist[enumerate]{leftmargin=*,label=\textup{(\roman*)},itemsep=0.35em,topsep=0.35em}
\usepackage[colorlinks=true,linkcolor=blue!55!black,
  citecolor=blue,urlcolor=blue,
  bookmarksnumbered=true,bookmarksopen=true,bookmarksopenlevel=2,
  pdfpagemode=UseOutlines,
  pdfauthor={Sheng-Chen Mao},
  pdftitle={Sharp bounds for finite families and dilations of Fourier multipliers},
 ]{hyperref}

\numberwithin{equation}{section}

\newtheorem{theorem}{Theorem}[section]
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{corollary}[theorem]{Corollary}
\theoremstyle{definition}

\theoremstyle{remark}

\newcommand{\N}{\mathbb N}
\newcommand{\Z}{\mathbb Z}
\newcommand{\R}{\mathbb R}
\newcommand{\E}{\mathbb E}
\newcommand{\T}{\mathbb T}
\newcommand{\F}{\mathcal F}
\newcommand{\Sch}{\mathcal S}
\newcommand{\D}{\mathscr D}
\newcommand{\M}{\mathcal M}
\newcommand{\A}{\mathfrak A}
\newcommand{\B}{\mathfrak B}
\newcommand{\cN}{\mathcal N}
\newcommand{\one}{\mathbf 1}
\newcommand{\av}[1]{\langle #1\rangle}
\newcommand{\ft}[1]{\widehat{#1}}
\DeclareMathOperator{\supp}{supp}
\newcommand{\ghs}{Grafakos, Honz\'ik, and Seeger}
\newcommand{\cghs}{Christ, Grafakos, Honz\'ik, and Seeger}
\newcommand{\lp}{Littlewood--Paley}
\newcommand{\mikh}{Mikhlin--H\"ormander}
\newcommand{\LN}{L_N}
\newcommand{\Yc}{\mathcal Y}
\newcommand{\Hc}{\mathcal H}
\newcommand{\Vc}{\mathcal V}
\newcommand{\Uc}{\mathcal U}
\newcommand{\Bnorm}[1]{\|#1\|_{B^{d/2}_{2,s}}}
\newcommand{\cdil}{\mathcal C}
\title{\Large\bfseries Sharp bounds for finite families and dilations\\of Fourier multipliers}
\author{Sheng-Chen Mao \qquad Zhang Ye}
\date{}

\begin{document}
\maketitle

\pdfbookmark[1]{Abstract}{abs}
\noindent\textbf{Abstract.}
We study two maximal operators on $\R^d$, one associated with $N$ Fourier multipliers and the other with all dilations of a single multiplier. For symbols in the unit ball of the localized kernel space $Y(r',\alpha)$, the sharp $L^p$ bound for the finite maximum has order $(\log(2N))^{\max\{1/2,\,1-\alpha/d\}}$ whenever $2<r<\infty$, $\alpha>d/r$, and $\max\{2,d/\alpha\}<p<\infty$. For $1<p<\infty$, $q=\min(p,2)$, and $\alpha>d/q$, we characterize the decreasing majorants $w$ of the rearranged local $H^\alpha_q$ norms that imply a uniform bound for the dilation maximum. The optimal bound is comparable to $(\sum_{n\ge1} w_n^2/n)^{1/2}$, even for dyadic dilations of smooth radial symbols. We prove the upper bounds by estimating the entropy of the dual functions. For the converse, we construct frequency packets indexed by a binary tree so that one dilation selects all the packets along a prescribed path. At the critical index $d/2$, for symbols bounded by one with local $B^{d/2}_{2,s}$ norms at most one, the sharp $L^2$ bound for the finite maximum has order $\log(2N)$ for $s=1$ and equals $\sqrt N$ for $1<s\le\infty$.


\smallskip


\section{Introduction}

For $1<p<\infty$ the maximum of $N$ Fourier multipliers satisfying
uniform Mikhlin estimates has sharp $L^p$ growth of order
$\sqrt{\log(2N)}$. The lower bound follows from the construction of
\cghs{} \cite[Section~2]{CGHS05}, who also showed that the dyadic
dilations of a single smooth Mikhlin multiplier can have an unbounded
maximum. The matching upper bound is due to \ghs{}
\cite[Theorem~1.1]{GHS06}.

How much local smoothness is needed for the square root bound?
For dilations, what decay across frequency annuli ensures boundedness?
In \cite[Section~6]{GHS06}, \ghs{} posed both questions and singled
out the effect of low smoothness on $L^2$. We determine the sharp
growth for finite families and the optimal decay condition for
dilations in their respective settings. At the critical index on
$L^2$, the answer depends on how one sums the local kernel estimates.

\subsection{Main results}

We use the same dyadic localization for both problems.
For a bounded measurable symbol $m$ on $\R^d$, $d\ge1$, we write
$T_m f:=\F^{-1}(m\ft f)$ for $f\in\Sch(\R^d)$, where
$\ft f(\xi):=\int_{\R^d} f(x)e^{-2\pi i x\cdot\xi}\,dx$ and
$\check h:=\F^{-1}h$. The maximal operators associated with
$\mathbf m=(m_1,\ldots,m_N)$ and with $m$ are
\begin{equation}\label{ops}
 T^*_{\mathbf m}f:=\max_{1\le i\le N}|T_{m_i}f|,\quad
 D_mf:=\sup_{j\in\Z}|T_{m(2^j\cdot)}f|,\quad
 M_mf:=\sup_{t>0}|T_{m(t\cdot)}f|.
\end{equation}
We allow complex-valued symbols and functions. A bound on Schwartz
functions extends by sublinearity and density to $L^p$. For $M_m$ in \eqref{ops}, the
substitution $\eta=t\xi$ in the Fourier integral and dominated
convergence imply continuity in $t>0$ for each Schwartz function.
The supremum may therefore be taken over a countable dense set.
For countable families we use a supremum in $T^*_{\mathbf m}$.

The Mikhlin estimates mentioned above are
\begin{equation}\label{mih}
 \sup_{\xi\ne0}|\xi|^{|\nu|}|\partial^\nu m(\xi)|<\infty
 \qquad\text{for every multi-index $\nu$}.
\end{equation}
To quantify the smoothness needed in place of \eqref{mih}, we follow
\ghs{} \cite[Section~1]{GHS06}. We choose
$\phi\in C_c^\infty(\{1/2<|\xi|<2\})$ with
$\sum_{k\in\Z}\phi(2^{-k}\xi)=1$ for $\xi\ne0$ and an even
$\eta_0\in C_c^\infty(\R^d)$ equal to one on $|x|\le1/2$ and supported
in $|x|\le1$. With $\eta_\ell(x):=\eta_0(2^{-\ell}x)-\eta_0(2^{1-\ell}x)$
for $\ell\ge1$, the local symbols, their kernels, and the kernel norm are
\begin{equation}\label{yn}
 h_k[m]:=\phi\,m(2^k\cdot),\quad K_k[m]:=\F^{-1}h_k[m],\quad
 \|m\|_{Y(a,\alpha)}:=\sup_{k\in\Z}\sum_{\ell\ge0}
 2^{\alpha\ell}\|\eta_\ell K_k[m]\|_a .
\end{equation}
By compactness of $\supp\phi$ we can choose $\delta_*$ so small that on
\begin{equation}\label{band}
 U:=\{1-\delta_*<|\xi|<1+\delta_*\},\qquad 0<\delta_*<1/10,
\end{equation}
only the central term in the partition can be nonzero, so $\phi=1$
there. In particular, if $\supp b_h\subset U$ for each $h$ and
the sum below is bounded, then
\begin{equation}\label{bloc}
 m=\sum_{h\in\Z} b_h(2^{-h}\cdot)
 \quad\Longrightarrow\quad h_k[m]=b_k\quad(k\in\Z).
\end{equation}
We will use \eqref{bloc} to count the nonzero local norms in the examples.

\smallskip
\noindent\emph{Finite families.}
For a class $\mathcal E$ of bounded symbols we measure the largest
possible norm of $T^*_{\mathbf m}$ in \eqref{ops} by
\begin{equation}\label{nrm}
 \cN_p(N,\mathcal E):=\sup_{m_1,\ldots,m_N\in\mathcal E}
 \|T^*_{\mathbf m}\|_{p\to p},\quad
 \Yc(a,\alpha):=\{m:\|m\|_{Y(a,\alpha)}\le1\},\quad
 \LN:=\log(2N).
\end{equation}
For $2<r\le p<\infty$ and $\alpha>d/r$, \ghs{}
\cite[p.~377, (6.1)--(6.2) and Problem~1]{GHS06} obtained
$\cN_p(N,\Yc(r',\alpha))\lesssim\LN^{1/r'}$ and asked whether
$\LN^{1/2}$ would suffice. The answer depends on $\alpha$.

\begin{theorem}\label{fin}
Let $2<r<\infty$, $\alpha>d/r$, and $\max\{2,d/\alpha\}<p<\infty$.
Then
\begin{equation}\label{fbd}
 \cN_p(N,\Yc(r',\alpha))
 \sim \LN^{\max\{1/2,\,1-\alpha/d\}} .
\end{equation}
\end{theorem}

In the range $p\ge r$ of Problem~1, the square root bound holds
precisely for $\alpha\ge d/2$. For $d/r<\alpha\le d/2$ and
$d/\alpha<v<\min\{p,r\}$, the embedding
$Y(r',\alpha)\subset Y(v',\alpha)$ in \eqref{kern} and the estimate
in \cite[(6.2)]{GHS06} yield a bound of order $\LN^{1-1/v}$.
For $v$ close to $d/\alpha$ the loss in the exponent is arbitrarily
small. In \eqref{fbd} we remove the loss and prove sharpness
even for $\max\{2,d/\alpha\}<p<r$.

\smallskip
\noindent\emph{Dilations.}
When $m_i=m(2^i\cdot)$, each column of local symbols in \eqref{yn}
is a translate of the same sequence, since $h_k[m_i]=h_{k+i}[m]$.
The relevant quantity is the distribution of its local Sobolev norms.
We use $\|h\|_{H^\alpha_q}:=\|(I-(2\pi)^{-2}\Delta)^{\alpha/2}h\|_q$
and, for $1<p<\infty$, write
\begin{equation}\label{om}
 q:=\min(p,2),\quad \omega(k):=\|h_k[m]\|_{H^\alpha_q},\quad
 z^*(n):=\inf\{\lambda\ge0:\#\{k:|z(k)|>\lambda\}<n\}.
\end{equation}
Our ranks start at $n=1$, so that $z^*(1)=\sup_k|z(k)|$.
We compare the two quantities
\begin{equation}\label{bb}
 \A(z):=\left(\sum_{n\ge1}\frac{z^*(n)^2}{n}\right)^{1/2},
 \qquad
 \B(z):=\sum_{n\ge1}\frac{z^*(n)}{n\sqrt{\log(2+n)}}.
\end{equation}
Under the hypothesis $\alpha>d/q$, \cghs{}
\cite[Corollary~1.3]{CGHS05} proved that $\sum_n\omega^*(n)/n<\infty$
suffices for $L^p$ boundedness of $M_m$. With the weaker decay
$\B(\omega)<\infty$, \ghs{} \cite[Theorem~1.3]{GHS06} established the
bound for $D_m$ in the same smoothness range. For $M_m$ they required
$\alpha>d/p+1/p'$ if $p\le2$ and $\alpha>d/2+1/p$ if $p>2$.
Motivated by a Rademacher series estimate, they asked in
\cite[p.~378, Problem~3]{GHS06} whether, for sufficiently large
$\alpha$, one could assume only
\begin{equation}\label{gl}
 \omega^*(n)\lesssim (\log(2+n))^{-1/2}.
\end{equation}

Throughout, $w=(w_n)_{n\ge1}$ denotes a bounded nonnegative
nonincreasing sequence. For $\omega$ as in \eqref{om} we set
\begin{equation}\label{uw}
 \Uc(w):=\{m:\omega^*(n)\le w_n\text{ for every }n\ge1\}.
\end{equation}

\begin{theorem}\label{dil}
Let $1<p<\infty$ and $\alpha>d/q$, with $q$ as in \eqref{om}. Then
\begin{equation}\label{dbd}
 \sup_{m\in\Uc(w)}\|D_m\|_{p\to p}
 \sim\sup_{m\in\Uc(w)}\|M_m\|_{p\to p}
 \sim\A(w).
\end{equation}
The lower bound holds already for real radial $C_c^\infty$ symbols.
If $\A(w)=\infty$, there is a single real radial $m\in\Uc(w)\cap
C^\infty(\R^d)$ satisfying \eqref{mih} for which $D_m$ is unbounded on $L^p$.
\end{theorem}

The necessity of $\A(w)<\infty$ in \eqref{dbd} concerns the entire
class $\Uc(w)$ in \eqref{uw}. For an individual symbol we have
$\|D_m\|_{p\to p}\le\|M_m\|_{p\to p}\lesssim\A(\omega)$, but finiteness
of $\A(\omega)$ is unnecessary. For example, $m\equiv1$ satisfies
$M_m f=|f|$ although $\omega(k)=\|\phi\|_{H^\alpha_q}$ for every $k$.

In \cite[Section~7.1]{CGHS05}, \cghs{} asked for which $s>1$ the
condition $\sum_n\omega^*(n)^s/n<\infty$ suffices and excluded $s>2$.
For $1<s\le2$ this condition implies $\A(\omega)<\infty$ by
\eqref{bb}, since it bounds $\omega^*(1)$. Thus \eqref{dbd} settles
the remaining range. On the other hand, $w_n=(\log(2+n))^{-1/2}$
satisfies $\A(w)=\infty$. By Theorem~\ref{dil}, the proposed decay
\eqref{gl} fails even for $D_m$ and smooth radial symbols.

To compare the three conditions, we group the ranks. For $u_j:=2^{j/2}w_{2^{2^j}}$, $j\ge0$, we have
\begin{equation}\label{group}
 \B(w)\sim w_1+\|u\|_{\ell^1},\quad
 \A(w)\sim w_1+\|u\|_{\ell^2},\quad
 \sup_{n\ge1}w_n\sqrt{\log(2+n)}\sim w_1+\|u\|_{\ell^\infty}.
\end{equation}

Indeed, on $2^{2^j}\le n<2^{2^{j+1}}$ the harmonic sum is comparable
to $2^j$, and monotonicity bounds $w_n$ by the values at the two
endpoints. For example, if $w_n=(\log n)^{-1/2}(\log\log n)^{-\gamma}$
for large $n$, the sharp condition is $\gamma>1/2$, whereas
$\B(w)<\infty$ requires $\gamma>1$.

To quantify the failure of \eqref{gl}, we consider the class
$\Uc_K$ of symbols satisfying
$\#\{k:\omega(k)>0\}\le K$ and $\omega^*(n)\le(\log(2+n))^{-1/2}$.

\begin{corollary}\label{loss}
Under the assumptions on $p$ and $\alpha$ in Theorem~\ref{dil},
for every $K\ge1$,
\begin{equation}\label{kbd}
 \sup_{m\in\Uc_K}\|D_m\|_{p\to p}
 \sim \sup_{m\in\Uc_K}\|M_m\|_{p\to p}
 \sim \sqrt{\log\log(3+K)} .
\end{equation}
\end{corollary}

\noindent\emph{The critical index on $L^2$.}
In \cite[p.~377, Problem~2]{GHS06}, \ghs{} asked how far one can weaken
the smoothness hypotheses on $L^2$, in particular for dilations with
local Sobolev regularity below $d/2$. We consider the Sobolev scale
and the critical Besov scale. At and below $d/2$ the local Sobolev
norm need not control the size of a symbol, so we impose the bound
$\|m\|_\infty\le1$ separately.

For $1\le s\le\infty$, we define the inhomogeneous Besov norm
and the corresponding classes of symbols by
\begin{align}
 \Bnorm{h}&:=\big\|\big(2^{\ell d/2}\|\eta_\ell\check h\|_2\big)_{\ell\ge0}
                  \big\|_{\ell^s},\label{besn}\\
 \Hc_\alpha&:=\{m:\|m\|_\infty\le1,\ \sup_k\|h_k[m]\|_{H^\alpha_2}\le1\},
 \quad \alpha\ge0,\label{hcl}\\
 \Vc_s&:=\{m:\|m\|_\infty\le1,\ \sup_k\Bnorm{h_k[m]}\le1\}.\label{cls}
\end{align}
Since the $\eta_\ell$ form a smooth partition in the variable dual
to the symbol, $B^{d/2}_{2,2}=H^{d/2}_2$ with equivalent norms by
Plancherel's theorem. For $s=1$, Cauchy--Schwarz on each shell in
\eqref{besn} and the partition by $\phi$ imply
$\|m\|_\infty\lesssim\|m\|_{Y(2,d/2)}$.

\begin{theorem}\label{crit}
For every $N\ge1$,
\begin{align}
 \cN_2(N,\Hc_\alpha)&\sim \LN^{1/2} &&(\alpha>d/2),\label{high}\\
 \cN_2(N,\Yc(2,d/2))&\sim\cN_2(N,\Vc_1)\sim \LN,\label{cbd}\\
 \cN_2(N,\Hc_\alpha)&=\cN_2(N,\Vc_s)=\sqrt N
 &&(0\le\alpha\le d/2,\ 1<s\le\infty).\label{root}
\end{align}
There is a real $m\in C^\infty(\R^d)$ satisfying \eqref{mih} such
that $\B(\omega)<\infty$ at $q=2$, $\alpha=d/2$, while $D_m$ is
unbounded on $L^2$.
\end{theorem}

In \eqref{root} we compute a supremum over families. It remains
$\sqrt N$ if we replace the local bounds in \eqref{hcl}--\eqref{cls} by
arbitrarily small positive constants and keep the size bound one.
In contrast, absolute summation over the shells in \eqref{besn}
reduces the growth to the logarithmic order in \eqref{cbd}.

For dilations, $\B(\omega)<\infty$ implies $\A(\omega)<\infty$
by \eqref{group}. Combining \eqref{dbd} with the counterexample in
Theorem~\ref{crit}, we see that $\alpha>d/2$ is the exact Sobolev
range on $L^2$ for both maxima under the decay hypothesis of
\ghs{} \cite[(1.10)]{GHS06}. The same example works at all lower
orders by Plancherel's theorem. In Proposition~\ref{extra} we also
consider the effect of prescribing the local size of the symbol.

\subsection{Methods and comparison with earlier results}

For finite families we must estimate maximal averages beyond the
range of the usual vector-valued inequality. For dilations we must
also sum the contributions of annuli with different local norms.

\smallskip
\noindent\emph{Finite maxima.}
In their proof of the square root bound, \ghs{}
\cite[Sections~3--4]{GHS06} used the exponential good-$\lambda$
inequality of Chang, Wilson, and Wolff \cite{CWW85}. A single square
function dominates the martingale square functions of all $N$
transforms. The exponential decay then compensates for the factor
$N$ in the distribution estimate. For kernels measured in $L^{r'}$,
the corresponding maximal averages involve $r$th powers. The sequence
exponent in the vector-valued maximal inequality of Fefferman and Stein
\cite{FS71} would be $2/r$, which is at most one for $r\ge2$.

We instead average the differences of conditional expectations over
translations of one dyadic grid. The multiplier identity \eqref{tent}
allows us to transfer a martingale difference to each dual function
in \eqref{form}. The entropy of the $N$ nonnegative components controls
both a weighted sum of their conditional variances and the
contribution of scales on which a component grows rapidly relative
to an ancestor. We use local $L^2$ estimates on the other scales.
On the exceptional scales the weighted weak type bound \eqref{wbd}
yields the exponent $1-\alpha/d$ in \eqref{fbd} without a limiting
argument in $r$. Translations of periodic functions show that this
exponent is necessary when $\alpha<d/2$.

The freedom to translate the kernels independently is relevant here.
Under product derivative conditions, Honz\'ik
\cite[Theorem~1.1]{Hon14} obtained the sharp order $(\log(2N))^{d/2}$.
For symbols constant on dyadic rectangles, Kamont, Karagulyan, and
Lacey \cite[Theorems~1.1 and~1.2]{KKL26} compare the maximal operator
with Haar martingale transforms and obtain the same order in the
worst case. Karagulyan, Lacey, and Navoyan
\cite[Theorem~1]{KLN25} proved a bound of order $\LN^{1/2}$ for
scalar combinations of a common sequence of kernels satisfying their
conditions (k1)--(k6). In \eqref{yn}, both the shape and the location
of $K_k[m_i]$ may vary with $i$.

\smallskip
\noindent\emph{Dilation maxima.}
Dappa and Trebels \cite[Sections~3 and~5]{DT85} used square functions
to estimate maxima over dilations. For slowly decreasing local norms,
\cghs{} \cite[Sections~3--5]{CGHS05} grouped the annuli by size and
applied a tiling argument. Summing the finite-family estimates of
\ghs{} as in \cite[Section~5]{GHS06} leads to the $\ell^1$ condition
in \eqref{group}. To obtain the $\ell^2$ condition there, we estimate
all ranks simultaneously. We regularize $t\log t$ at $n^{-2}$, multiply
the resulting variance estimates by $w_n^2-w_{n+1}^2$, and sum by parts.
The bound in \eqref{rbd} is uniform over independent permutations in
each frequency column. This permits a simultaneous estimate for the
increments of the dilation parameter. Repeating a rank $R$ times
increases the squared bound by at most a factor of order $\log(2R)$,
which the smoothness assumption $\alpha>d/q$ allows us to absorb.

Why does the Rademacher model suggest a weaker condition?
For the Rademacher functions $r_j$, \ghs{}
\cite[Proposition~2.3]{GHS06} proved the estimate
\begin{equation}\label{rad}
 \left\|\sup_{k\in\Z}\left|\sum_{j\ge1} b_{j-k}a_j r_j\right|\right\|_{L^2(0,1)}
 \lesssim \|a\|_{\ell^2}\sup_{n\ge1} b^*(n)\sqrt{\log(2+n)} .
\end{equation}
The coefficients $a_j$ in \eqref{rad} are scalars. In our example,
the amplitude of each frequency packet depends on the signs of
packets at lower frequencies. Tree systems of this kind occur in
work on directional Hilbert transforms by Karagulyan \cite{Kar07}
and by {\L}aba, Marinelli, and Pramanik \cite{LMP19}. Here all choices
must be integer translates of a single coefficient sequence.
The identity \eqref{code} ensures that a single translate selects
exactly the nodes on one path. The count of distinct coefficients at
each depth accounts for the weight $1/n$ in $\A(w)$ in \eqref{bb}.

\smallskip
\noindent\emph{Local smoothness at the critical index.}
With square summability across annuli, Lee and Seo
\cite[Theorem~1.1]{LS23} established an $L^2$ bound for $M_m$ using
local $B^s_{\infty,\infty}$ norms with $s>1/2$. For dilation sets of
uniform covering exponent $\kappa<1$ on rescaled dyadic intervals,
they obtained the threshold $s>\kappa/2$ in
\cite[Theorem~1.1]{LS26}. Such local norms control pointwise
oscillation. In contrast, the $H^{d/2}_2$ norm can be arbitrarily
small for a symbol with prescribed values on small balls. We use
this fact and concentration of the Fej\'er kernel to obtain the exact
supremum in \eqref{root}. For $s=1$ the norm in \eqref{besn}
controls the symbol pointwise. The logarithm in \eqref{cbd} then
arises from two factors of $\LN^{1/2}$, one from the maximum on a single annulus and the other
from the sum over annuli.

For radial symbols, Lee, Rogers, and Seeger \cite[Theorem~1.2]{LRS14} proved
$L^{p,u'}\to L^p$ estimates for profiles in $B^{d(1/2-1/p)}_{2,u}$
supported in $(1/2,2)$, where $d\ge2$, $2(d+1)/(d-1)<p<\infty$,
and $p'\le u\le\infty$. The radial examples for \eqref{dbd} use
arbitrarily many annuli.

\subsection{Notation and outline}

In the proofs we write
$\av x:=(1+|x|^2)^{1/2}$, $1/p+1/p'=1$, $\N=\{1,2,\ldots\}$, and
$\T=\R/\Z$ with normalized Lebesgue measure. Logarithms are natural
unless the base is specified. For a cube $Q$ with sides parallel to
the coordinate axes, $cQ$ denotes the concentric cube with side length
$c$ times that of $Q$. Our conventions for averages and maximal
functions are
\begin{equation}\label{avg}
 \av f_Q:=\frac1{|Q|}\int_Q f,\qquad
 \M f(x):=\sup_{Q\ni x}\av{|f|}_Q,\qquad
 \M_u f:=(\M(|f|^u))^{1/u}\quad (u\ge1).
\end{equation}
Implicit constants may depend on the dimension, the exponents,
and the cutoffs. They are independent of the cardinalities, the
majorant, and the functions being estimated. For the standard
convolution, maximal, and Fourier transform inequalities we follow
Grafakos \cite[Chapters~1 and~2]{Gra14}.

This paper is organized as follows. In Section~\ref{tool} we derive the dual estimate common to the
three problems. In Section~\ref{fam} we prove the sharp bound
\eqref{fbd} in Theorem~\ref{fin}. In Section~\ref{dila} we pass from dyadic to
arbitrary dilations and prove the converse in \eqref{dbd}.
In Section~\ref{endp} we establish the $L^2$ estimates
\eqref{high}--\eqref{root} and construct the dilation counterexamples.
In Section~\ref{open} we prove the bounds \eqref{gapb} in
Proposition~\ref{last} and discuss the remaining endpoint.

\section{Martingale differences and entropy estimates}\label{tool}

Averaging over translations of the dyadic grid lets us express each
annular multiplier in terms of a martingale difference. On the dual
side we can then estimate either the contribution of exceptional
scales or a weighted sum of the differences. The second estimate
depends on the decreasing rearrangement of the weights at each scale.

\subsection{Averaging over translated grids and duality}\label{dual}

We first recover an annular multiplier by averaging a single
martingale difference. For this calculation we assume that the
family is finite, that $K_k[m_i]\in L^1$ for every $i,k$, and that
$\ft f\in C_c^\infty(\R^d\setminus\{0\})$. Only finitely many levels
contribute. In each application the required integrability follows
from the kernel estimates.

We denote by $\D_k$ the cubes of side $2^{-k}/8$ in a common
translate of the standard dyadic grid, by $E_k$ the corresponding
conditional expectation, and by $\Delta_k:=E_{k+1}-E_k$ the martingale
difference. We translate the entire grid by a vector uniformly
distributed over a fundamental cube at the coarsest level in the
sum. Its reduction modulo each finer side length is uniform.
For $a=2^{-k}/8$ the probability that $x$ and $y$ belong to the
same cube is $\prod_{\nu=1}^d(1-|x_\nu-y_\nu|/a)_+$. Thus the
average of $E_k$ is convolution with this tent function divided by
$a^d$. Taking Fourier transforms, we obtain
\begin{equation}\label{tent}
 \ft{\E\Delta_k F}(\xi)=b(2^{-k}\xi)\ft F(\xi),\qquad
 b(\xi):=B(\xi/2)-B(\xi),\quad
 B(\xi):=\prod_{\nu=1}^d
 \left(\frac{\sin(\pi\xi_\nu/8)}{\pi\xi_\nu/8}\right)^2 .
\end{equation}
The identity \eqref{tent} extends from $L^1\cap L^2$ to $L^2$.
On $\supp\phi$ we have $B(\xi/2)>0$ and
$B(\xi)=B(\xi/2)\prod_\nu\cos^2(\pi\xi_\nu/16)<B(\xi/2)$.
Hence we may choose an annular cutoff $\psi\in C_c^\infty(\{b>0\})$
equal to one on $\supp\phi$. We will use the square function
\begin{equation}\label{lp}
 \ft{F_k}(\xi):=(\psi/b)(2^{-k}\xi)\ft f(\xi),\qquad
 S f:=\left(\sum_k|F_k|^2\right)^{1/2},\qquad
 \|S f\|_p\lesssim_p\|f\|_p .
\end{equation}
The estimate for $S f$ in \eqref{lp} follows from Grafakos
\cite[Theorem~6.1.2, (6.1.4)]{Gra14}, since $\F^{-1}(\psi/b)$ is a
Schwartz function of mean zero. We will also use its dual form.
If $\supp\ft f_j\subset\{(7/8)2^{k_j}\le|\xi|\le(9/8)2^{k_j}\}$
for distinct integers $k_j$, then
\begin{equation}\label{rev}
 \Big\|\sum_j f_j\Big\|_p
 \lesssim_p\Big\|\Big(\sum_j|f_j|^2\Big)^{1/2}\Big\|_p .
\end{equation}
In the dual pairing we apply the square function estimate to
the test function with a smooth annular cutoff equal to one on
$\{7/8\le|\xi|\le9/8\}$ and use Cauchy--Schwarz in $j$.

Writing $K_{ik}:=K_k[m_i]$ as in \eqref{yn}, we obtain the representation
\begin{equation}\label{repr}
 U_{ik}(x):=\int_{\R^d} K_{ik}(y)F_k(x-2^{-k}y)\,dy,\qquad
 T_{m_i}f=\E\sum_k\Delta_k U_{ik}.
\end{equation}
Indeed, $\ft{U_{ik}}(\xi)=\phi(2^{-k}\xi)m_i(\xi)\ft{F_k}(\xi)$.
Multiplication by $b(2^{-k}\xi)$ cancels the denominator in \eqref{lp},
and the sum of the remaining cutoffs is one.

For each grid we seek a bound of the form
\begin{equation}\label{form}
 \int_{\R^d}\sum_{i,k}|\Delta_k g_i|\,|U_{ik}|
 \le C_*\|g\|_{p'}\|S f\|_p,\qquad g_i\ge0,\quad g:=\sum_i g_i .
\end{equation}
To deduce $\|T^*_{\mathbf m}\|_{p\to p}\lesssim_p C_*$ from
\eqref{form}, we test the maximum against a nonnegative bounded
function $h$ of compact support. Choosing the least maximizing index
and a phase at each point, we obtain complex functions $h_i$ with
$\sum_i|h_i|=h$ and $\sum_i h_i T_{m_i}f=hT^*_{\mathbf m}f$.
Since $U_{ik},h_i\in L^2$, Fubini's theorem and self-adjointness
allow us to transfer $\Delta_k$ in \eqref{repr} to $h_i$.
The positive and negative parts of the real and imaginary components
of the $h_i$ form four families, each with $\sum_i g_i\le h$.
Applying \eqref{form} to each family, averaging over translations,
and using \eqref{lp}, we obtain the asserted bound.

For general $f\in\Sch$ we replace $\ft f$ by
$[\zeta(\xi/R)-\zeta(R\xi)]\ft f(\xi)$, where $\zeta\in C_c^\infty$
equals one near zero. As $R\to\infty$, the first convolution converges
to $f$ in $L^p$ by the approximate identity theorem, and the second
has $L^p$ norm at most $R^{-d/p'}\|\check\zeta\|_p\|f\|_1$.
The Fourier transforms converge in $L^1$, so the transforms under
each bounded multiplier converge uniformly. Fatou's lemma proves
the bound for finite families. Monotone convergence over increasing
finite subfamilies and density then yield the countable case.

\subsection{Entropy bounds for growth and rearranged weights}\label{mart}

We estimate $\Delta_k g_i$ in \eqref{form} both on levels of rapid
growth and with weights ordered independently at each level.

We work on one grid and sum over a finite interval of levels $k$.
Earlier averages refer to that grid as well. For nonnegative functions
$g_1,\ldots,g_N$ with sum $g$ as in \eqref{form}, we write
$x_{ki}:=E_k g_i$ and interpret $0/0$ as zero.
For $0<\gamma<d$ and $H\in\N$ we define
\begin{align}
 A_k&:=\sum_i\frac{E_k|\Delta_k g_i|^2}{x_{ki}},&
 \mathcal B_{ki}(H)&:=\bigcup_{m=1}^H\{x_{ki}>2^{\gamma m}x_{k-m,i}\},
 & b_k(H)&:=\sum_i x_{ki}\one_{\mathcal B_{ki}(H)} .\label{ab}
\end{align}

\begin{proposition}\label{prop}
Suppose $1<v<\infty$ and $g\in L^v$. For $A_k$ and $b_k(H)$
as in \eqref{ab}, we have
\begin{equation}\label{ent}
 \left\|\sum_k A_k\right\|_v\lesssim \LN\|g\|_v,\qquad
 \left\|\sum_k b_k(H)\right\|_v\lesssim_\gamma (\LN+H)\|g\|_v .
\end{equation}

If $a_{ik}\ge0$ and the decreasing rearrangement of each column
$(a_{ik})_i$ is bounded termwise by $w$, then
\begin{equation}\label{rbd}
 \left\|\left(\sum_k\left(\sum_i a_{ik}|\Delta_k g_i|\right)^2
            \right)^{1/2}\right\|_v
 \lesssim \A(w)\|g\|_v .
\end{equation}
All constants are uniform in the grid and the interval of levels.
\end{proposition}

\begin{proof}
We prove local integral estimates on stopped cubes and then pass
to $L^v$ by a second stopping argument. For \eqref{rbd} we may
truncate $w$ after $N$ and assume $\A(w)=1$ by homogeneity. If $w=0$
the left side vanishes.

On a cube $Q\in\D_j$ with $m_Q:=\av g_Q>0$ we stop at the maximal
proper dyadic subcubes $P$ for which $m_P>2m_Q$. Cubes of zero
average contribute nothing. A parent at level $k\ge j$ is active if
it lies in $Q$ and is contained in no stopped cube. We denote the
union of these parents by $G_k(Q)$. The difference at the parent of
a stopped child is therefore counted. On $G_k(Q)$ we have
$E_k g\le2m_Q$ and $E_{k+1}g\le2^{d+1}m_Q$. We terminate the construction
one level below the last parent in the sum. Dividing each $g_i$ by
$m_Q$, we may assume $m_Q=1$ for the local estimates.

\smallskip
\noindent\emph{A regularized entropy estimate.}
For $0\le a\le1$ we consider the convex function
$\Phi_a(t)=(t+a)\log(t+a)-a\log a$ with $0\log0=0$.
Writing $x_i=x_{ki}$ and $y_i=x_{k+1,i}$, we have $E_k y_i=x_i$
and $0\le y_i\le2^d x_i$. It follows that
\begin{equation}\label{gap}
 A_k(a):=\sum_i\frac{E_k|\Delta_k g_i|^2}{x_i+a}
 \lesssim_d \sum_i\big(E_k\Phi_a(y_i)-\Phi_a(x_i)\big).
\end{equation}
Indeed, for $x_i>0$ the second derivative $\Phi_a''(t)=1/(t+a)$
is bounded below by $2^{-d}/(x_i+a)$ between $x_i$ and $y_i$.
The linear term vanishes under $E_k$. Continuity covers the endpoint
$y_i=0$, and $x_i=0$ forces $y_i=0$ on the parent.

When we integrate \eqref{gap} over $G_k(Q)$ and sum in $k$, the
terms on continuing children cancel. The terminal cubes are the
first stops and the remaining cubes just below the last parent level.
On these cubes the component averages sum to at most $2^{d+1}$ and
their total integral is $|Q|$. For $a=0$ the initial entropy is at
least $-\log N$ by Jensen's inequality and the terminal entropy
is at most $(d+1)\log 2$ times the sum of the averages.
For $a>0$ subtracting $\Phi_a'(0)t$ from $\Phi_a(t)$ leaves the
difference in \eqref{gap} unchanged. The remainder lies between
zero and $t\log(1+2^{d+1}/a)$ on $[0,2^{d+1}]$. Consequently
\begin{equation}\label{ener}
 \sum_{k\ge j}\int_{G_k(Q)} A_k(a)\lesssim_d |Q|
 \begin{cases}
 \LN,&a=0,\\
 \log(2/a),&0<a\le1 .
 \end{cases}
\end{equation}
In particular, $A_k(0)$ coincides with $A_k$ in \eqref{ab}.

\smallskip
\noindent\emph{Rearranged weights.}
For each $k$ we assign distinct ranks $r_i$ so that $a_{ik}\le w_{r_i}$
and set $d_n=w_n^2-w_{n+1}^2$ for $1\le n\le N$, with $w_{N+1}=0$.
Since $\sum_i(x_i+r_i^{-2})\le2+\sum_{n\ge1}n^{-2}$ on an active
parent, Cauchy--Schwarz yields
\begin{align}
 C_k&:=E_k\left(\sum_i a_{ik}|\Delta_k g_i|\right)^2
 \lesssim\sum_i \frac{w_{r_i}^2 E_k|\Delta_k g_i|^2}{x_i+r_i^{-2}}
 \le\sum_{n=1}^N d_n A_k(n^{-2}).\label{cc}
\end{align}
The last inequality uses $w_{r_i}^2=\sum_{n\ge r_i}d_n$ and
$n^{-2}\le r_i^{-2}$ for $n\ge r_i$. By \eqref{ener} and summation
by parts,
\[
 \sum_{k\ge j}\int_{G_k(Q)}C_k
 \lesssim |Q|\sum_{n=1}^N d_n\log(2n^2)
 \lesssim |Q|\sum_{n=1}^N w_n^2/n=|Q|.
\]
This is the only step in which ranks enter. No relation between
permutations at different levels is needed.

\smallskip
\noindent\emph{Growth of averages.}
To estimate $b_k(H)$ in \eqref{ab}, we mark a step $l$ for component
$i$ when $x_{l+1,i}>2^{\gamma/2}x_{li}$. We denote this event by
$J_{li}$. At a point of $G_k(Q)\cap\mathcal B_{ki}(H)$ with
$k\ge j+H$, there is some $1\le m\le H$ for which
$x_{ki}>2^{\gamma m}x_{k-m,i}$. The ancestors in $[k-m,k)$ are
active and their $i$th averages are positive. If $a$ of these steps
are marked, then
\begin{equation*}
 \gamma m<\log_2(x_{ki}/x_{k-m,i})
 \le da+\tfrac{\gamma}{2}(m-a).
\end{equation*}
Thus at least a fraction $\gamma/(2d)$ of the steps are marked.
On each path, we count the eligible endpoints $k$ by first selecting
the largest one and deleting every eligible endpoint in $(k-m,k]$.
Repeating this procedure on the remaining endpoints produces disjoint
intervals of steps. Each interval contains at least $\gamma m/(2d)$
marks and accounts for at most $m$ deleted endpoints. The total
number of eligible endpoints is therefore at most $2d/\gamma$ times
the number of active marked steps.

Since $G_k(Q)\cap\mathcal B_{ki}(H)$ is measurable at level $k$,
we can replace $x_{ki}$ by $g_i$ in its integral. After the path count
we can replace $g_i$ by $x_{l+1,i}$ on $G_l(Q)\cap J_{li}$. Thus
\begin{align*}
 \sum_{k\ge j+H}\int_{G_k(Q)} b_k(H)
 &\lesssim_\gamma \sum_{l\ge j}\sum_i
       \int_{G_l(Q)} x_{l+1,i}\one_{J_{li}}\\
 &\lesssim_\gamma\sum_{l\ge j}\int_{G_l(Q)} A_l
 \lesssim_\gamma \LN |Q| .
\end{align*}
The second inequality follows from
$y_i\one_{\{y_i>2^{\gamma/2}x_i\}}\lesssim_\gamma (y_i-x_i)^2/x_i$.
For the first $H$ levels the bound $b_k(H)\le E_k g$ contributes
at most $H|Q|$. This term accounts for comparisons with ancestors
of $Q$.

\smallskip
\noindent\emph{Passage to $L^v$.}
Returning to the original $g_i$, we apply the following argument
to each of the three choices
\begin{equation*}
 (c_k,h):=(A_k/\LN,1),\quad (b_k(H)/(\LN+H),1),\quad (C_k,2).
\end{equation*}
Here $C_k$ is defined by \eqref{cc} for the unscaled functions
$g_i$ and $\A(w)=1$. By homogeneity,
$\sum_{k\ge j}\int_{G_k(Q)}c_k\le C|Q|m_Q^h$.
Also $c_k\lesssim m_Q^h$ on $G_k(Q)$ since
$|\Delta_k g_i|\le 2^d x_{ki}$ and $a_{ik}\le1$.
We impose a second stopping condition. If the running sum of $c_k$
from level $j$ first exceeds $4C m_Q^h$ on an active parent, we
stop on all its children. Such parents are disjoint and their
total measure is at most $|Q|/4$ by the integral bound.
The original stopping cubes occupy at most $|Q|/2$ since
$2m_Q\sum_P|P|\le\sum_P\int_P g\le m_Q|Q|$. On each path we use
the first of the two stops and repeat the argument on the stopped
cubes. The bound on a single $c_k$ controls the excess over the
threshold.

Starting at every cube of the first level, we obtain a collection
$\mathcal P$ such that
\begin{equation*}
 \left(\sum_k c_k\right)^{1/h}
 \lesssim \sum_{Q\in\mathcal P}m_Q\one_Q .
\end{equation*}
The sets $E_Q$ left after deleting the next stopping cubes are disjoint,
with $|E_Q|\ge |Q|/4$. For any nonnegative $z\in L^{v'}$,
\begin{equation*}
 \sum_{Q\in\mathcal P}|Q|m_Q\av z_Q
 \le4\sum_{Q\in\mathcal P}\int_{E_Q}\M g\,\M z
 \lesssim_v\|g\|_v\|z\|_{v'} .
\end{equation*}
By duality we obtain \eqref{ent}. For \eqref{rbd}, the square
inside the conditional expectation in \eqref{cc} is constant on
each child and hence bounded by $2^d C_k$. Rescaling $w$ completes
the proof of the weighted estimate.
\end{proof}

\subsection{Rearrangement of the local kernel norms}

For the dilation problem we need to estimate the maximum over
several scales and several increments of the dilation parameter at
once. The order of the kernel norms may change with the frequency
index $k$. To apply \eqref{rbd} we arrange the norms in columns.
For $1<u<\min(p,2)$, $\beta>d/u$, and a finite or countable family
$\mathbf m$, we set
\begin{equation}\label{aik}
 a_{ik}:=\|\av{\cdot}^{\beta} K_k[m_i]\|_{u'} .
\end{equation}

\begin{proposition}\label{mat}
If the decreasing rearrangement of each column $(a_{ik})_i$ in
\eqref{aik} is bounded by $w$, then
$\|T^*_{\mathbf m}\|_{p\to p}\lesssim\A(w)$ uniformly in $\mathbf m$.
\end{proposition}

\begin{proof}
Since $\beta>d/u$, H\"older's inequality in \eqref{aik} implies
$\|K_{ik}\|_1\lesssim a_{ik}$. Applying it in \eqref{repr} on the
ball $|y|\le1$ and the shells $2^{\ell-1}<|y|\le2^\ell$,
$\ell\ge1$, we obtain
\begin{equation*}
 |U_{ik}(x)|\lesssim a_{ik}\sum_{\ell\ge0}
 2^{-\ell(\beta-d/u)}\M_u F_k(x)
 \lesssim a_{ik}\M_u F_k(x).
\end{equation*}
For finitely many rows we use Cauchy--Schwarz in $k$, H\"older's
inequality in $x$, and the rank estimate \eqref{rbd} with $v=p'$.
It follows that
\begin{equation*}
 \int\sum_{i,k}|\Delta_k g_i|\,|U_{ik}|
 \lesssim \A(w)\|g\|_{p'}
 \left\|\left(\sum_k|\M_u F_k|^2\right)^{1/2}\right\|_p
 \lesssim \A(w)\|g\|_{p'}\|S f\|_p .
\end{equation*}
For the last step we apply the Fefferman--Stein inequality to
$|F_k|^u$ with exponents $p/u>1$ and $2/u>1$, as in Grafakos
\cite[Theorem~5.6.6, (5.6.25)]{Gra14}. This proves \eqref{form} with
$C_*\lesssim\A(w)$, uniformly over all finite subfamilies. The
countable case follows as in Section~\ref{dual}.
\end{proof}

\section{Sharp bounds for finite families}\label{fam}

We prove \eqref{fbd} by distinguishing two types of scales in the
dual form \eqref{form}. When the averages of the dual functions grow
slowly, a local $L^2$ estimate for the convolution suffices. On the
remaining scales we combine the growth estimate for $b_k(H)$ in
\eqref{ent} with a weighted weak type inequality. For the lower
bound we use independent phase choices at and above the critical index
and translations of periodic functions below it.

\subsection{A weighted estimate for the exceptional scales}

For $u\ge2$, taking $u$th powers in the maximal averages $\M_u F_k$
of \eqref{avg} leads to the sequence exponent $2/u\le1$. We can
still estimate the dual pairing if we control the sum of the weights
$b_k$. The exponent of $D$ in Lemma~\ref{pair} determines the power of $\LN$ in
\eqref{fbd} when $\alpha\le d/2$.

\begin{lemma}\label{pair}
Let $2\le u<p<\infty$ and $D\ge1$. Suppose $0\le g\in L^{p'}$,
$0\le b_k\le\M g$, and $\|\sum_k b_k\|_{p'}\le D\|g\|_{p'}$.
For every finite sequence $(F_k)$ in $L^p$,
\begin{equation}\label{wbd}
 \int\sum_k b_k\M_u F_k\lesssim_{p,u}
 D^{1-1/u}\|g\|_{p'}\left\|\left(\sum_k|F_k|^2\right)^{1/2}\right\|_p .
\end{equation}
\end{lemma}

\begin{proof}
We write $S=(\sum_k|F_k|^2)^{1/2}$ and $G=\M g$. By homogeneity
we may assume $\|S\|_p=\|g\|_{p'}=1$, scaling $b_k$ with $g$.
If either norm vanishes, so does the pairing. We split each
$\M_u F_k$ at the variable threshold $\lambda=D^{-1/u}G^{1/(p-1)}$.
For the part below $\lambda$, H\"older's inequality yields
\[
 \int \lambda\sum_k b_k\le D^{-1/u}\|G\|_{p'}^{1/(p-1)}
                  \left\|\sum_k b_k\right\|_{p'}\lesssim D^{1-1/u}.
\]
For the excess over $\lambda$ we use the weight
$W_z=G\one_{\{\lambda<z\}}$, which satisfies
$0\le W_z\le(D^{1/u}z)^{p-1}$. We apply the weighted weak type
$(1,1)$ inequality of Fefferman and Stein \cite{FS71} in the form
stated by Saito and Tanaka \cite[(1.2)]{ST18}. Their cubes may be
rotated, but each lies in an axis-parallel cube of comparable volume,
so the maximal functions are comparable to $\M$ in \eqref{avg}.
At height $z^u$, with function $|F_k|^u$ and weight $W_z$, we obtain
\[
 \int_{\{\M_u F_k>z\}}W_z
 \lesssim z^{-u}\int |F_k|^u\M W_z .
\]
One may truncate the function and weight to balls and pass to the
limit by monotone convergence. Since $\sum_k |F_k|^u\le S^u$,
layer integration and $b_k\le G$ yield
\begin{align*}
 \int\sum_k b_k(\M_u F_k-\lambda)_+
 &\lesssim\int S^u\int_0^\infty
     \min\big\{\M G,(D^{1/u}z)^{p-1}\big\}\frac{dz}{z^u}\\
 &\lesssim D^{1-1/u}\int S^u(\M G)^{(p-u)/(p-1)}
 \lesssim D^{1-1/u}.
\end{align*}
The two terms in the minimum coincide at
$z=D^{-1/u}(\M G)^{1/(p-1)}$. Splitting there, we obtain convergent
integrals at both ends since $1<u<p$. The last inequality follows
from H\"older's inequality with exponents $p/u$ and $p/(p-u)$ and
the bound $\|\M G\|_{p'}\lesssim\|g\|_{p'}$. Combining the two parts
proves \eqref{wbd}.
\end{proof}

\subsection{Local square integrals and growth of the dual averages}

The kernel norm in \eqref{yn} controls two different quantities on
each spatial shell. We use its $L^1$ consequence for the local square
integral and its $L^{u'}$ consequence for the pairing in \eqref{wbd}.
The comparison of $x_{ki}$ with its ancestor at the scale of the
shell determines which estimate applies.

\begin{proof}[Proof of the upper bound in \eqref{fbd}]
For $m_i\in\Yc(r',\alpha)$ as in \eqref{nrm}, we set
\begin{equation*}
 \delta:=\alpha-d/r>0,\qquad s:=\max\{2,d/\alpha\}.
\end{equation*}
Then $2\le s<\min\{r,p\}$ and $1-1/s=\max\{1/2,1-\alpha/d\}$.
For $1<u\le r$ we write
$c_{ik\ell}(u):=2^{\alpha\ell}\|\eta_\ell K_{ik}\|_{u'}$.
We first show that
\begin{equation}\label{kern}
 \sum_{\ell\ge0}c_{ik\ell}(u)\lesssim1,\qquad
 \|\eta_\ell K_{ik}\|_1\lesssim2^{-\delta\ell}.
\end{equation}
The second inequality follows from H\"older's inequality on a ball of
radius $2^\ell$ with $u=r$. In particular, $K_{ik}\in L^1$.
To verify the first inequality in \eqref{kern}, we choose a Schwartz
function $\vartheta$ with $\ft\vartheta=1$ on $\supp\phi$.
Then $K_{ik}=\sum_{j\ge0}\vartheta*(\eta_j K_{ik})$.
When $|j-\ell|\le3$, Young's inequality applies with
$1+1/u'=1/v+1/r'$ since $u'\ge r'$ implies $v\ge1$.
For $|j-\ell|>3$ only the part of $\vartheta$ on
$|y|\gtrsim 2^{\max(j,\ell)}$ occurs after multiplication by $\eta_\ell$.
Its $L^v$ norm is $O_A(2^{-A\max(j,\ell)})$ for every $A>0$.
Multiplying by $2^{\alpha\ell}$ and summing with $A>\alpha$ proves
\eqref{kern}.

If $\alpha>d/2$, there exists $1<v<2$ with $d/v<\alpha$.
By \eqref{kern} the $Y(v',d/v)$ norms are uniformly bounded.
Since $p>v$, the upper bound in \eqref{fbd} follows directly from
\ghs{} \cite[Theorem~1.1]{GHS06}. We may thus assume
$d/r<\alpha\le d/2$, so that $s=d/\alpha$.

We denote by $U_{ik\ell}$ the integral defining $U_{ik}$ in
\eqref{repr} with kernel $\eta_\ell K_{ik}$. By H\"older's inequality,
\begin{equation}\label{shell}
 |U_{ik\ell}|\lesssim c_{ik\ell}(u)2^{-\ell(\alpha-d/u)}\M_u F_k,\qquad
 \sum_{\ell\ge0}|U_{ik\ell}|\lesssim \M_s F_k .
\end{equation}
For the second estimate in \eqref{shell} we take $u=s$ and sum
the coefficients $c_{ik\ell}(s)$ by \eqref{kern}. This is where
the absolute summability in \eqref{yn} matters, since $\alpha=d/s$.

\smallskip
\noindent\emph{Local square integrals.}
With $0<\gamma<\min\{d,2\delta\}$ and $x_{ki}$ as in Section~\ref{mart},
we divide each shell contribution to \eqref{form} according to the set
\begin{equation}\label{reg}
 G_{ik\ell}:=\{x_{ki}\le2^{\gamma\ell}x_{k-\ell,i}\}.
\end{equation}
We first estimate the integral over $G_{ik\ell}$. We may assume
$g\ne0$, so that $G:=\M g$ is positive and finite almost everywhere.
For a cube $Q$ at level
$k-\ell$ the convolution samples $F_k$ only on $cQ$ for an absolute
constant $c$, since the radius is at most $2^{\ell-k}$. By Young's
inequality and \eqref{kern},
\begin{equation}\label{loc}
 \int_Q |U_{ik\ell}|^2\lesssim
  2^{-2\delta\ell}\int_{cQ}|F_k|^2 .
\end{equation}
To sum the local estimates \eqref{loc} over $i$, we use
$x_{ki}\le2^{\gamma\ell}\av{g_i}_Q$ on $Q\cap G_{ik\ell}$.
Since $G\ge\av g_Q$ on $Q$ and $1-p'<0$, for $\av g_Q>0$ we obtain
\begin{align}
 \sum_i\int_{Q\cap G_{ik\ell}} x_{ki}|U_{ik\ell}|^2G^{1-p'}
 &\le 2^{\gamma\ell}\av g_Q^{1-p'}
       \sum_i \av{g_i}_Q\int_Q |U_{ik\ell}|^2\notag\\
 &\lesssim 2^{-(2\delta-\gamma)\ell}
            \av g_Q^{2-p'}\int_{cQ}|F_k|^2\notag\\
 &\lesssim 2^{-(2\delta-\gamma)\ell}\int_{cQ}G^{2-p'}|F_k|^2 .
 \label{wloc}
\end{align}
The last inequality uses $2-p'>0$ and
$\av g_Q\le c^d\inf_{cQ}G$. Cubes of zero average contribute zero.
Summing first over $Q$ of the same size, using bounded overlap of the
$cQ$, and then over $k$, controls the weighted square integral.

By constancy on the children and the definition of $A_k$ in
\eqref{ab}, $\sum_i|\Delta_k g_i|^2/x_{ki}\le2^d A_k$.
Applying Cauchy--Schwarz jointly in $x,i,k$ with weights $G^{p'-1}$
and $G^{1-p'}$, we deduce from \eqref{wloc} that the contribution
of this shell on $G_{ik\ell}$ is at most
\begin{equation}\label{good}
 C2^{-(\delta-\gamma/2)\ell}
 \left(\int G^{p'-1}\sum_k A_k\right)^{1/2}
 \left(\int G^{2-p'}(S f)^2\right)^{1/2}.
\end{equation}
By \eqref{ent} of Proposition~\ref{prop} and H\"older's inequality,
\begin{align*}
 \int G^{p'-1}\sum_k A_k
 &\le\|G\|_{p'}^{p'-1}\left\|\sum_k A_k\right\|_{p'}
 \lesssim\LN\|g\|_{p'}^{p'},\\
 \int G^{2-p'}(S f)^2
 &\le \|G\|_{p'}^{2-p'}\|S f\|_p^2
 \lesssim\|g\|_{p'}^{2-p'}\|S f\|_p^2 .
\end{align*}
In the second line $(2-p')/p'+2/p=1$. The series in \eqref{good} thus
sums to at most $C\LN^{1/2}\|g\|_{p'}\|S f\|_p$.

\smallskip
\noindent\emph{Exceptional scales.}
On the complement of $G_{ik\ell}$ in \eqref{reg} we use the bound
$|\Delta_k g_i|\le 2^d x_{ki}$. For $H=\lceil\LN\rceil$ and
$1\le\ell\le H$, this complement lies in $\mathcal B_{ki}(H)$
from \eqref{ab}. It is empty for $\ell=0$. Summing \eqref{shell}
first for each $i,k,x$, we bound this part of the pairing by
\begin{equation*}
 C\int\sum_k b_k(H)\M_s F_k
 \lesssim \LN^{1-1/s}\|g\|_{p'}\|S f\|_p .
\end{equation*}
Indeed, $b_k(H)\le E_k g\le G$, and by \eqref{ent} we may use
$D=C_\gamma(\LN+H)$ and $u=s$ in \eqref{wbd}.

For $\ell>H$ we choose $s<u<\min\{p,r\}$, so that
$\kappa:=\alpha-d/u>0$. On each shell we use the larger set
$\mathcal B_{ki}(\ell)$ and apply \eqref{wbd} with
$D=C_\gamma(\LN+\ell)$. By \eqref{shell} and \eqref{ent}, the
remaining contribution is at most
\begin{equation*}
 C\sum_{\ell>H}2^{-\kappa\ell}(\LN+\ell)^{1-1/u}
        \|g\|_{p'}\|S f\|_p\lesssim\|g\|_{p'}\|S f\|_p .
\end{equation*}
Both choices of exponent are strictly less than $p$, even if $p=r$.
Together these estimates prove \eqref{form} with
$C_*\lesssim \LN^{1-1/s}$.
\end{proof}

\subsection{Lower bounds by phase selection and translation}\label{low}

Phase selection alone yields the square root bound. To obtain the
larger power in \eqref{fbd} below $d/2$, we also translate a function
on each annulus. We first estimate how translation affects the kernel
norm in \eqref{yn}. We will need the same estimate at the critical
index in Section~\ref{bes}.

Suppose $B\ge1$, $y\in\R^d$,
$1<a<\infty$, and $|H(x)|\lesssim_A B^{-d}\av{x/B-y}^{-A}$ for
every $A>0$. For $\alpha>0$,
\begin{equation}\label{move}
 \sum_{\ell\ge0}2^{\alpha\ell}\|\eta_\ell H\|_a
 \lesssim B^{\alpha-d/a'}\av y^\alpha .
\end{equation}
Indeed, for $2^\ell\le8B\av y$ the estimate
$\|H\|_a\lesssim B^{-d/a'}$ reduces the sum to a geometric series.
On the remaining shells $|x/B-y|\gtrsim 2^\ell/B$, whence
$\|\eta_\ell H\|_a\lesssim_M B^{-d/a'}(2^\ell/B)^{-M}$ for every
$M>0$. Summation with $M>\alpha$ proves \eqref{move}.

For the examples below and in Sections~\ref{tree} and~\ref{sob},
we choose a nonnegative Schwartz function $\rho$ with
\begin{equation}\label{rho}
 \supp\ft\rho\subset B(0,1),\qquad \rho\ge1\quad\text{on }[-1,2]^d.
\end{equation}
For instance, $\rho(x)=C|h_0(\epsilon x)|^2$ has these properties if
$\ft h_0\in C_c^\infty$, $h_0(0)\ne0$, $\epsilon$ is sufficiently
small, and $C$ is sufficiently large.

\begin{proof}[Proof of the lower bound in \eqref{fbd}]
We choose a real radial $\chi\in C_c^\infty(\{3/4<|\xi|<5/4\})$
equal to one for $0.9\le|\xi|\le1.1$.

We first recall the phase construction of \cghs{} \cite[Section~2]{CGHS05}.
With $\delta_*$ as in \eqref{band}, we choose an integer $j_0\ge1$
such that $2^{1-10 j_0}<\delta_*$. For $q_j=10(j_0+j)$,
$v_j=2^{q_j}e_1$, $\Sigma=\{1,-1,i,-i\}$, and $\sigma\in\Sigma^n$,
the test function and symbols are
\begin{equation}\label{four}
 f_n(x):=\rho(x)\sum_{j=1}^n e^{2\pi i v_j\cdot x},\qquad
 m_\sigma(\xi):=\sum_{j=1}^n\sigma_j\chi(2^{-q_j}\xi).
\end{equation}
The local norms of $m_\sigma$ in \eqref{four} are uniformly bounded
at every prescribed order, since the local symbols range over a
finite list. The frequency supports lie in the annuli of \eqref{rev},
so $\|f_n\|_p\lesssim_p\sqrt n\|\rho\|_p$.
Choosing each phase to put the corresponding exponential within
$\pi/4$ of the positive real axis yields
$\max_\sigma|T_{m_\sigma}f_n|\ge n\rho/\sqrt2$.
There are $4^n$ choices. This is the lower bound in
\cite[(1.5)]{GHS06}, in a form we will reuse in Section~\ref{bes}.

For $\alpha<d/2$ we seek the larger power in \eqref{fbd}.
Our construction uses a periodic function with a positive lower
bound near the origin and small mean absolute value. For a large
integer $n$ we set $R=n^{1/d}$ and choose $h\in\Sch$ with even,
nonnegative, nonzero Fourier transform supported in
$0.95<|\xi|<1.05$. Its periodization is
\begin{equation*}
 H_R(y):=\sum_{v\in\Z^d}h(y-Rv).
\end{equation*}
As $R\to\infty$, rapid decay of $h$ implies $H_R\to h$ uniformly
on compact sets. Since $h(0)>0$, there are $c,\varepsilon>0$
independent of $n$ such that $H_R\ge c$ on $|y|\le\varepsilon$ for
large $n$. The same decay on the centered period cube implies
$\|H_R\|_\infty\lesssim1$. The Fourier coefficient at $v/R$ is
$R^{-d}\ft h(v/R)$ by integration over one period. By uniqueness
of Fourier series, as in Grafakos \cite[Proposition~3.2.4]{Gra14},
$H_R$ is a trigonometric polynomial with all frequencies in the
stated annulus.

We take $k_0$ to be the smallest integer with $2^{k_0}\ge8\sqrt d\,R$
and set $k_j=k_0+4j$. For independent random vectors $u_j$ uniformly
distributed on $[0,R)^d$, we consider
\begin{equation*}
 f_j(x):=\rho(x) H_R(2^{k_j}x-u_j),\qquad f:=\sum_{j=1}^n f_j .
\end{equation*}
For fixed $x$ the variables $X_j:=|H_R(2^{k_j}x-u_j)|$ are bounded
independently of $n$, and $\E X_j\le R^{-d}\|h\|_1$.
Since $e^t-1\lesssim t$ on this bounded range,
\begin{equation*}
 \E\exp\left(\sum_jX_j\right)=\prod_j\E e^{X_j}
 \le(1+C/n)^n\le e^C,\qquad
 \E\|f\|_p^p\lesssim_p\|\rho\|_p^p .
\end{equation*}
For the second estimate we have used $t^p\lesssim_p e^t$ for $t\ge0$
and integrated against $\rho^p$. Thus some choice of the $u_j$ satisfies
$\|f\|_p\lesssim_p1$. The separation of the frequencies and the support
condition on $\ft\rho$ in \eqref{rho} imply
$\chi(2^{-k_j}\cdot)\ft f=\ft{f_j}$.

It remains to align the translates near points of the unit cube.
A regular grid contains a Euclidean $\varepsilon2^{-k_n}$-net $Z$
of the cube with $\#Z\lesssim 2^{dk_n}\le Cn2^{4dn}\le\exp(C_0 n)$.
For each $z\in Z$ we take $y_{j,z}\in[-R/2,R/2]^d$ congruent to
$2^{k_j}z-u_j$ modulo $R\Z^d$ and define
\begin{equation}\label{trans}
 m_z(\xi):=R^{-\alpha}\sum_{j=1}^n
 \chi(2^{-k_j}\xi)\exp(-2\pi i\,2^{-k_j} y_{j,z}\cdot\xi).
\end{equation}
At each $k$ at most one summand of $m_z$ in \eqref{trans}
contributes to $h_k[m_z]$, and then $|k-k_j|\le1$.
Thus $K_k[m_z]$ is $R^{-\alpha}$ times the translate of one of
finitely many Schwartz functions by $2^{k-k_j}y_{j,z}$.
By \eqref{move} with $B=1$ and $a=r'$,
$\|m_z\|_{Y(r',\alpha)}\lesssim R^{-\alpha}(1+R)^\alpha\lesssim1$.
For each $x$ in the unit cube there exists $z\in Z$ with
$|x-z|\le\varepsilon2^{-k_n}$. By periodicity,
\begin{equation*}
 T_{m_z} f(x)=R^{-\alpha}\sum_{j=1}^n
 \rho(x-2^{-k_j}y_{j,z})H_R(2^{k_j}(x-z))
 \ge c nR^{-\alpha}= c n^{1-\alpha/d}.
\end{equation*}
All arguments of $\rho$ lie in $[-1,2]^d$ as required by \eqref{rho}.
In either construction the number of symbols is at most $\exp(C_0 n)$,
after increasing $C_0$ if necessary. For large $N$ we take
$n=\lfloor(\log N)/C_0\rfloor$, rescale by a constant independent of
$n$, and append zero symbols. For bounded $N$ one nonzero smooth
symbol supported in $U$ suffices. This proves the lower bound in
\eqref{fbd}.
\end{proof}

\section{Sharp rearrangement bounds for dilations}\label{dila}

For every frequency index $k$ the family of dyadic dilations has the
same rearranged local norms. We first exploit this observation to
prove the upper bound in \eqref{dbd} for all dilations. For the
converse we construct a single sequence of coefficients whose integer
translates select the paths of a binary tree. Counting the coefficients
of each size then yields the necessary condition on $w$.

\subsection{From dyadic to arbitrary dilations}

The strict inequality $\alpha>d/q$ allows us to choose a maximal
average of order $u<q$ in \eqref{avg} and still have enough smoothness
to estimate the increments of the dilation parameter. We use
Proposition~\ref{mat} first for the dyadic dilations and then for
each successive refinement of a mesh in $[1,2]$.

\begin{proof}[Proof of the upper bound in \eqref{dbd}]
We may assume $\A(\omega)<\infty$. Since $\alpha>d/q$, we can
choose $1<u<q$ and $d/u<\beta<\alpha$. For brevity we write
$h_l=h_l[m]$ and $H_l=K_l[m]$ as in \eqref{yn}. Applying the
Hausdorff--Young inequality to $(I-(2\pi)^{-2}\Delta)^{\alpha/2}h_l$
with $1<q\le2$, we deduce from \eqref{om} that
$\|\av{\cdot}^{\alpha}H_l\|_{q'}\le\omega(l)$.
Since $H_l=\vartheta*H_l$ with $\vartheta$ as in the proof of
\eqref{kern}, we may differentiate the Schwartz factor. Using
$\av{x+y}^{\alpha}\lesssim_\alpha\av x^\alpha\av y^\alpha$
and Young's inequality with $1+1/u'=1/v+1/q'$, we obtain
\begin{equation}\label{grad}
 \|\av{\cdot}^{\alpha}H_l\|_{u'}
 +\|\av{\cdot}^{\alpha}\nabla H_l\|_{u'}\lesssim\omega(l).
\end{equation}
In particular, $H_l\in L^1$, so $h_l$ has a continuous representative.
The partition of unity supplies a continuous representative of $m$
away from the origin. For $m_i=m(2^i\cdot)$, the entry $a_{ik}$
in \eqref{aik} is at most $C\omega(k+i)$ by \eqref{grad}. Thus
$\|D_m\|_{p\to p}\lesssim\A(\omega)$ by Proposition~\ref{mat}.

For general dilations $t=2^jv$ with $1\le v\le2$, we introduce
\begin{equation}\label{mesh}
 K_{j,k}(v):=\F^{-1}\big[\phi\,m(2^{j+k}v\,\cdot)\big],\qquad
 \Omega(l):=\sum_{|a|\le4}\omega(l+a).
\end{equation}
For $0<\varepsilon<\min\{1,\alpha-\beta\}$ we claim that
\begin{equation}\label{incr}
 \|\av{\cdot}^{\beta}(K_{j,k}(v)-K_{j,k}(v'))\|_{u'}
 \lesssim |v-v'|^\varepsilon\,\Omega(j+k).
\end{equation}
For $\xi\in\supp\phi$ and $l=j+k$, the partition of unity implies
$m(2^l v\xi)=\sum_{|a|\le4} h_{l+a}(2^{-a}v\xi)$.
Before convolution with $\check\phi$, a typical kernel is
$V_c(x):=c^{-d}H_{l+a}(x/c)$ with $c:=2^{-a}v$ in a compact
subinterval of $(0,\infty)$. Its derivative in $c$ is
\begin{equation*}
 \partial_c V_c(x)=-c^{-d-1}\big(dH_{l+a}(x/c)+(x/c)\cdot\nabla H_{l+a}(x/c)\big).
\end{equation*}
For $R\ge1$, scaling in \eqref{grad} yields
\begin{align*}
 \|\one_{\{|x|\le R\}}\av{x}^{\beta}\partial_c V_c\|_{u'}
 &\lesssim R^{\max\{0,1+\beta-\alpha\}}\omega(l+a),\\
 \|\one_{\{|x|>R\}}\av{x}^{\beta} V_c\|_{u'}
 &\lesssim R^{\beta-\alpha}\omega(l+a).
\end{align*}
For $v\ne v'$ we take $R=|v-v'|^{-1}$. Integrating the derivative
on the ball and using the triangle inequality on its complement,
we obtain a factor $|v-v'|^{\min\{1,\alpha-\beta\}}$. Convolution
with $\check\phi$ is bounded in the same weighted space by Young's
inequality. Summing over $a$ as in \eqref{mesh} proves \eqref{incr}.

To estimate the rearrangement of the increments, we denote by $z^{[R]}$
the sequence obtained by repeating each entry of $z$ exactly $R$
times, $R\in\N$. Recall the functional $\A$ in \eqref{bb}. We have
\begin{align}
 \A(z^{[R]})^2
 &=\sum_{n\ge1}z^*(n)^2\sum_{s=(n-1)R+1}^{nR}\frac1s
 \lesssim (1+\log R)\A(z)^2,\label{mul}\\
 \Omega^*(9(n-1)+1)&\le9\omega^*(n),\qquad
 \A(\Omega)\lesssim\A(\omega).\label{rep}
\end{align}
In \eqref{mul} the inner sum is at most $1/(n-1)$ for $n\ge2$.
For $\Omega$ in \eqref{mesh}, at most $9(n-1)$ indices can have
any of the nine summands strictly larger than $\omega^*(n)$.
The estimate \eqref{rep} now follows from \eqref{mul} with $R=9$.

For $1\le v<2$ we write $v_b:=1+2^{-b}\lfloor 2^b(v-1)\rfloor$, $b\ge0$.
At level $b$ there are at most $2^b$ possible pairs $(v_b,v_{b-1})$.
We index the rows by these pairs and $j\in\Z$, using the symbols $m(2^j v_b\cdot)-m(2^j v_{b-1}\cdot)$.
It follows from \eqref{incr} that each column is majorized after
rearrangement by $C2^{-b\varepsilon}(\Omega^{[2^b]})^*$.
By Proposition~\ref{mat}
and \eqref{mul}--\eqref{rep}, the norm of the maximum at level $b$
is at most
$C2^{-b\varepsilon}\sqrt{1+b}\,\A(\omega)$.
Combining these bounds with the dyadic estimate, we obtain
\begin{equation*}
 \left\|\sup_{j\in\Z,\,1\le v<2}|T_{m(2^j v_B\cdot)}f|\right\|_p
 \lesssim \left(1+\sum_{b=1}^B 2^{-b\varepsilon}\sqrt{1+b}\right)
 \A(\omega)\|f\|_p .
\end{equation*}
The series converges, and the nested meshes have dense union in
$[1,2]$. By continuity in $t$ on Schwartz functions and monotone
convergence, $\|M_m f\|_p\lesssim\A(\omega)\|f\|_p$.
Since $\omega^*\le w$ on $\Uc(w)$ by \eqref{uw}, density completes
the proof of the upper bound in \eqref{dbd}.
\end{proof}

\subsection{Selection of a binary path by one dyadic dilation}\label{tree}

To prove the lower bound in \eqref{dbd} we assign the frequencies of
a binary tree so that a single dilation selects a prescribed path.
The number of distinct coefficients needed at each depth must be
independent of the number of preceding nodes. We also require a bound
uniform in the radii of the balls on which the cutoff is one, since
these radii will tend to zero in Section~\ref{ex}.

\begin{lemma}\label{bin}
Let $a_1,\ldots,a_n\ge0$ and $0<\delta_0<1/8$.
Suppose $\chi_0\in C_c^\infty(\{3/4<|\xi|<5/4\})$ equals one on
$B(e_1,\delta_0)\cup B(-e_1,\delta_0)$.
There are pairwise disjoint sets $I_l\subset 10\N$ of cardinality $2^l$
and signs $\epsilon_h\in\{-1,1\}$ such that
\begin{equation}\label{treeb}
 m(\xi):=\sum_{l=1}^n a_l\sum_{h\in I_l}\epsilon_h\chi_0(2^{-h}\xi),
 \qquad
 \|D_m\|_{p\to p}\gtrsim_{d,p}\Big(\sum_{l=1}^n a_l^2\Big)^{1/2},
 \quad 1<p<\infty .
\end{equation}
The implicit constant is independent of $\delta_0$ and $\chi_0$.
The construction can be placed above any prescribed frequency index.
There is a finite interval of indices containing the $I_l$ such that
the same lower bound holds after adding any locally finite sum of
terms supported in $2^h\{3/4<|\xi|<5/4\}$ with $h\in10\N$ outside
that interval, provided the resulting symbol is bounded.
\end{lemma}

\begin{proof}
\emph{Choice of indices.}
We describe the arithmetic of the indices before choosing the gaps
between successive levels. For a path
$\sigma=(\sigma_1,\ldots,\sigma_n)\in\{0,1\}^n$ we write
\begin{equation}\label{path}
 P(\sigma):=\sum_{s=1}^n \sigma_s2^{s-1},\qquad
 j_\sigma:=10P(\sigma).
\end{equation}
We use \eqref{path} for $P$ on shorter words as well, with
$P(\varnothing)=0$. At depth $t$, $1\le t\le n$, the nodes are
words $\tau$ of length $t-1$. We require the integers $C_t\in10\N$
to increase so rapidly that the intervals
$[C_t-10\cdot 2^n,C_t+10\cdot 2^n]$ are separated by gaps larger
than $100$ and lie above both zero and the prescribed index.
At $\tau$ we use a packet with central frequency $2^{k_\tau}$, where
\begin{equation}\label{node}
 k_\tau:=C_t-10P(\tau),\qquad l:=n-t+1 .
\end{equation}
The set $I_l$ consists of the $2^l$ indices $h$ obtained by varying
the last $l$ digits in
\begin{equation}\label{dig}
 h:=C_t+10\sum_{s=t}^n e_s2^{s-1},\qquad
 \epsilon_h:=(-1)^{e_t},\qquad e_s\in\{0,1\}.
\end{equation}
We set $b_h=a_l\epsilon_h$ for $h\in I_l$ and $b_h=0$ elsewhere.
For every node $\tau$ at depth $t$ we have the exact identity
\begin{equation}\label{code}
 b_{k_\tau+j_\sigma}=
 \begin{cases}
 a_{n-t+1}(-1)^{\sigma_t},&
             \tau=(\sigma_1,\ldots,\sigma_{t-1}),\\
 0,&\text{otherwise}.
 \end{cases}
\end{equation}
Indeed, the index lies in the interval reserved for $t$.
Membership in $I_l$ requires $P(\sigma)-P(\tau)$ to be divisible by
$2^{t-1}$. The residues of these two integers agree exactly when
$\tau$ is the indicated prefix. In this case the difference consists
of the remaining digits in \eqref{dig}. In particular, different
prefixes of a given length use the same set of coefficients.

\smallskip
\noindent\emph{Construction of the packets.}
We may assume that some $a_l$ is positive. Starting with
$E_\varnothing=\T$, we construct partitions of $\T$ recursively.
Suppose the sets $E_\tau$, $|\tau|=t-1$, already partition $\T$
up to null sets. We convolve their indicators with a common Fej\'er
kernel. By positivity and $L^1$ convergence of the Fej\'er means,
as in Grafakos \cite[Proposition~3.1.10 and proof of
Proposition~3.2.1]{Gra14}, a sufficiently large
order ensures that the resulting trigonometric polynomials satisfy
\begin{equation}\label{fej}
 P_\tau\ge0,\qquad \sum_{|\tau|=t-1}P_\tau=1,\qquad
 \sum_{|\tau|=t-1}\|P_\tau-\one_{E_\tau}\|_{L^1(\T)}<1/10 .
\end{equation}
Once the polynomials $P_\tau$ in \eqref{fej} are known, we choose
$C_t$ in \eqref{node} so large that for every node at depth $t$
\begin{equation}\label{gapk}
 1+\deg P_\tau<\delta_0 2^{k_\tau}
\end{equation}
and $k_\tau$ exceeds all preceding frequency indices by at least ten.
The sign of $c_\tau(y):=\cos(2\pi 2^{k_\tau}y)$ determines the next
partition. We assign the points of $E_\tau$ where $c_\tau\ge0$ to
$E_{\tau0}$ and the others to $E_{\tau1}$. The endpoints of the
intervals forming $E_\tau$ are dyadic rationals with denominators
dividing $2^{k_\tau}$, since the preceding cosine zeros have
denominators at most four times their frequencies. Each interval
therefore contains an integral number of periods, whence
\begin{equation}\label{cos}
 \int_{E_\tau}|c_\tau(y)|\,dy=(2/\pi)|E_\tau|.
\end{equation}

\smallskip
\noindent\emph{Norm estimates.}
With $\rho$ as in \eqref{rho}, we take
\begin{equation}\label{ftre}
 f(x):=\rho(x)\sum_{t=1}^n a_{n-t+1}
           \sum_{|\tau|=t-1}P_\tau(x_1)c_\tau(x_1).
\end{equation}
By \eqref{gapk}, the two balls of radius $1+\deg P_\tau$ centered
at $\pm2^{k_\tau}e_1$ that contain the Fourier support of the
$\tau$-term of \eqref{ftre} lie in the annulus of \eqref{rev}.
The integers $k_\tau$ are distinct by \eqref{node}, since $P$ is
injective on words of the same length and the intervals for distinct
depths are disjoint. By the reverse \lp{} estimate \eqref{rev} and
the partition property in \eqref{fej},
\begin{align}
 \|f\|_p
 &\lesssim_p\left\|\rho\left(\sum_{t=1}^n a_{n-t+1}^2
       \sum_{|\tau|=t-1}P_\tau(x_1)^2\right)^{1/2}\right\|_p
 \le\|\rho\|_p\left(\sum_{l=1}^n a_l^2\right)^{1/2}.\label{tin}
\end{align}
In particular, the bound in \eqref{tin} is independent of $\delta_0$.

On the Fourier support of the $\tau$-term of \eqref{ftre},
$m(2^{j_\sigma}\xi)$ equals $b_{k_\tau+j_\sigma}$. Indeed, by
\eqref{gapk} the rescaled balls lie where $\chi_0=1$, and distinct
indices are separated by at least ten. For almost every $x\in[0,1]^d$
there is a unique path $\sigma$ with $x_1\in E_\sigma$. If $\tau_t$
is its prefix of length $t-1$, then $(-1)^{\sigma_t}$ agrees with
the sign of $c_{\tau_t}(x_1)$ wherever the cosine is nonzero.
For the dilation $2^{j_\sigma}$ from \eqref{path}, the identity \eqref{code} implies that
all terms off this path vanish, including their approximation errors.
Since $\rho\ge1$ on the unit cube by \eqref{rho}, we conclude that
\begin{equation*}
 D_m f(x)\ge\sum_{t=1}^n a_{n-t+1}^2 P_{\tau_t}(x_1)|c_{\tau_t}(x_1)|.
\end{equation*}
Integrating over the unit cube and applying \eqref{fej} and \eqref{cos},
we obtain
\begin{equation*}
 \|D_m f\|_p\ge
 \sum_{t=1}^n a_{n-t+1}^2\sum_{|\tau|=t-1}
  \int_{E_\tau} P_\tau |c_\tau|
 \ge (2/\pi-1/10)\sum_{l=1}^n a_l^2 .
\end{equation*}
Together with \eqref{tin} this proves \eqref{treeb}.
The reserved interval can be taken from $C_1-10\cdot2^n-10$ to
$C_n+10\cdot2^n+10$. It contains all the indices $k_\tau+j_\sigma$
with a margin, so adding summands outside this interval at other
multiples of ten leaves every tested output unchanged.
\end{proof}

\subsection{Counting local norms and constructing a single symbol}

The tree estimate \eqref{treeb} is expressed in terms of the amplitudes
$a_l$, whereas the prescribed sequence $w$ bounds the local norms
in decreasing order. The identity \eqref{bloc} reduces the
comparison to counting the $2^l$ positions in each $I_l$. We then
combine disjoint finite constructions when $\A(w)$ diverges.

\begin{proof}[Proof of the lower bound and the converse in Theorem~\ref{dil}]
We choose a real radial $\chi_0\in C_c^\infty(U)$ equal to one
near the unit sphere and use $a_l=c w_{2^{l+1}}$ in \eqref{treeb},
where $c=\|\chi_0\|_{H^\alpha_q}^{-1}$. By \eqref{bloc}, each
nonzero coefficient in $I_l$ contributes exactly one local norm
$\omega(k)=w_{2^{l+1}}$. There are $2^l$ positions in $I_l$ and
$\sum_{j=1}^l 2^j<2^{l+1}$. In increasing order of $l$ the entries
are thus bounded termwise by $w$. This remains true after decreasing
rearrangement, even if some levels are omitted.

By \eqref{treeb} the supremum over these finite constructions is
bounded below by a constant times $(\sum_{l\ge1}a_l^2)^{1/2}$.
Testing $cw_1\chi_0$ on a function with Fourier support in the region
of constancy yields the separate lower bound $cw_1$. Grouping the
ranks in \eqref{bb} into dyadic intervals, we obtain
$\A(w)^2\sim w_1^2+\sum_{l\ge1}w_{2^{l+1}}^2$.
Together the compactly supported examples prove the lower bound
in \eqref{dbd}.

If $\A(w)=\infty$, we partition the positive integers into consecutive
finite intervals $J_b$ with $\sum_{l\in J_b}a_l^2\ge b^2$.
For each $b$ we apply Lemma~\ref{bin} with $n=\max J_b$ and
amplitudes $a_l\one_{J_b}(l)$. We place the corresponding frequency
intervals successively with gaps of at least $100$. In the resulting
sum, each $I_l$ with positive amplitude occurs only once, so the
preceding count still applies. Disjointness of the annuli and
boundedness of the coefficients ensure that the sum is smooth,
vanishes near zero, and satisfies \eqref{mih}. By the last assertion
of Lemma~\ref{bin}, the other blocks do not affect the test for block
$b$. Thus the ratios $\|D_m f\|_p/\|f\|_p$ are unbounded for this
single symbol in $\Uc(w)$.
\end{proof}

\begin{proof}[Proof of Corollary~\ref{loss}]
For $w_n=\one_{\{n\le K\}}/\sqrt{\log(2+n)}$ we have
$\Uc(w)=\Uc_K$ by \eqref{uw}. Since
$\A(w)^2=\sum_{n\le K}1/(n\log(2+n))\sim\log\log(3+K)$,
the equivalences in \eqref{kbd} follow from \eqref{dbd}.
\end{proof}

\section{Critical Sobolev and Besov bounds on \texorpdfstring{$L^2$}{L²}}\label{endp}

At smoothness $d/2$, the summation exponent in the Besov norm
\eqref{besn} determines whether the finite maximum has logarithmic
growth or attains the full Plancherel bound as a supremum. For $s=1$
we estimate a maximum of convolutions on a single annulus. For
$s>1$ we prescribe the values of a symbol on small balls at arbitrarily
small cost in the local norm. We then use the same construction to
test dilation maxima at and below the critical Sobolev index.

\subsection{The logarithmic bound for absolutely summable shell norms}\label{bes}

For $Y(2,d/2)$ we will obtain one factor $\sqrt{\LN}$ by taking a
maximum on a single frequency annulus. A second factor $\sqrt{\LN}$
comes from the sum over annuli. We show that spatial translations
and phase choices attain the two factors simultaneously.

For later use we prove the upper estimate assuming only that each
column $k$ has at most $N$ nonzero kernels. Their row indices may
depend on $k$.

\begin{proof}[Proof of \eqref{cbd}]
For $m_i\in\Yc(2,d/2)$ and each $k$ we consider
\begin{equation}\label{vk}
 V_k F(x):=\sup_i\left|\int K_{ik}(y)F(x-2^{-k}y)\,dy\right|.
\end{equation}
By Cauchy--Schwarz the contribution of shell $\ell$ to the $i$th
integral is at most $C2^{\ell d/2}\|\eta_\ell K_{ik}\|_2\M_2 F$.
Summing in $\ell$ by \eqref{yn}, we obtain $V_k F\lesssim \M_2 F$
and $\|K_{ik}\|_1\lesssim1$. Thus $V_k$ is bounded on $L^\infty$
and of weak type $(2,2)$ uniformly in $N$. Since at most $N$ kernels
are nonzero, $\|V_k\|_{1\to1}\lesssim N$.

For $\lambda>0$ we split $F$ at heights $c\lambda$ and $N\lambda$,
where $0<c<1$ is small enough that the first part contributes at most
$\lambda/3$. The weak $(2,2)$ and strong $(1,1)$ estimates on the
other parts yield
\[
 |\{V_k F>\lambda\}|
 \lesssim \lambda^{-2}\int_{c\lambda<|F|\le N\lambda}|F|^2
   +N\lambda^{-1}\int_{|F|>N\lambda}|F|.
\]
Integrating against $2\lambda\,d\lambda$, we obtain
\begin{equation}\label{one}
 \|V_kF\|_2^2\lesssim \big(\log(N/c)+1\big)\|F\|_2^2.
\end{equation}
Indeed, the inner integrals at a point of size $t>0$ are
$\int_{t/N}^{t/c}d\lambda/\lambda$ and $N\int_0^{t/N}d\lambda$,
respectively.

For the set $I_k$ of nonzero rows in column $k$, we use
\eqref{rbd} with $a_{ik}=\one_{I_k}(i)$, $w_n=\one_{\{n\le N\}}$,
and $v=2$. Since $|U_{ik}|\le V_k F_k$ by \eqref{repr} and
\eqref{vk}, Cauchy--Schwarz and \eqref{one} yield
\begin{equation}\label{col}
 \int\sum_{i,k}|\Delta_k g_i|\,|U_{ik}|
 \le \left\|\left(\sum_k\Big(\sum_{i\in I_k}|\Delta_k g_i|\Big)^2
                 \right)^{1/2}\right\|_2
       \left(\sum_k\|V_k F_k\|_2^2\right)^{1/2}
 \lesssim\LN\,\|g\|_2\|S f\|_2 .
\end{equation}
This proves the desired upper bound by \eqref{form}, first on finite
subfamilies and then by monotone convergence.

For the lower bound we recall the function $f_n$ and the phases
$\sigma\in\Sigma^n$ in \eqref{four}. Disjointness of the Fourier supports implies
$\|f_n\|_2=\sqrt n\|\rho\|_2$. We choose
$\theta\in C_c^\infty(B(0,2))$ equal to one on the unit ball.
For $z\in\Z^d$ with $|z|_\infty\le2^n$ and $\sigma\in\Sigma^n$,
the translated symbols are
\begin{equation}\label{zs}
 m_{z,\sigma}(\xi):=\av z^{-d/2}\sum_{j=1}^n
 \sigma_j e^{-2\pi i z\cdot(\xi-v_j)}\theta(\xi-v_j).
\end{equation}
At most one summand in \eqref{zs} contributes to $K_k[m_{z,\sigma}]$,
and then $k=q_j$ by \eqref{bloc} and the choice of $j_0$ in Section~\ref{low}.
Changing variables to $\zeta=2^k\xi-v_j$, we obtain
\[
 |K_k[m_{z,\sigma}](x)|
 =\av z^{-d/2}2^{-kd}|\check\theta(2^{-k}x-z)|.
\]
In \eqref{move} with $B=2^k$, $y=z$, $a=2$, and $\alpha=d/2$,
the power of $B$ vanishes and $\av z^{d/2}$ cancels the prefactor.
Thus $\|m_{z,\sigma}\|_{Y(2,d/2)}\lesssim1$. After rescaling by a
common constant, all symbols lie in both classes in \eqref{cbd}.

On $z+[0,1]^d$, the phase choice in \eqref{four} yields
\begin{equation*}
 \max_{\sigma}|T_{m_{z,\sigma}}f_n(x)|
 =\av z^{-d/2}\rho(x-z)
   \max_\sigma\left|\sum_{j=1}^n\sigma_j e^{2\pi i v_j\cdot x}\right|
 \ge 2^{-1/2}n\av z^{-d/2}.
\end{equation*}
The cubes have disjoint interiors. Each lattice shell
$2^{a-1}<|z|_\infty\le2^a$, $1\le a\le n$, contains
$\sim_d2^{ad}$ points. Thus the squared output norm is at least
$c n^2\sum_{|z|_\infty\le2^n}\av z^{-d}\gtrsim n^3$.
Consequently
\begin{equation}\label{zlb}
 \big\|\max_{z,\sigma}|T_{m_{z,\sigma}}f_n|\big\|_2\gtrsim n\|f_n\|_2 .
\end{equation}
There are at most $4^n(2^{n+1}+1)^d\le\exp(C_d n)$ symbols.
Taking $n=\lfloor(\log N)/C_d\rfloor$ in \eqref{zlb} proves
\eqref{cbd} for large $N$. A single smooth symbol suffices otherwise.
\end{proof}

\subsection{Prescribed values and the exact supremum for finite families}\label{sob}

The $H^{d/2}_2$ capacity of a point vanishes, as described by Adams
and Hedberg \cite[Chapter~2]{AH96}. For the exact supremum in
\eqref{root}, we need a function that takes prescribed values on
neighborhoods of finitely many points and has modulus at most one.
Averages of nested cutoffs meet both requirements and have small
$B^{d/2}_{2,s}$ norm for every $s>1$.

\begin{lemma}\label{bump}
Let $1<s\le\infty$. Given finitely many distinct points in an open set
$V\subset\R^d$ and complex values of modulus at most one at those points, there exists $b\in C_c^\infty(V)$, equal to the prescribed
values on neighborhoods of the points, with $\|b\|_\infty\le1$ and
$\Bnorm b+\|b\|_{H^{d/2}_2}$ arbitrarily small. For real data the
function can be taken real.
\end{lemma}

\begin{proof}
We choose a smooth function $0\le\zeta\le1$ supported in the unit
ball and equal to one near zero. For integers $J,L\ge1$ we average
its dilates by setting
\[
 B_{J,L}(\xi)=L^{-1}\sum_{a=J}^{J+L-1}\zeta(2^a\xi).
\]
If $h_a=\zeta(2^a\cdot)$ then
\[
 2^{\ell d/2}\|\eta_\ell\check h_a\|_2
 \lesssim 2^{d(\ell-a)}(1+2^{\ell-a})^{-2d}
 \lesssim 2^{-d|\ell-a|}.
\]
This follows from $\check h_a(x)=2^{-ad}\check\zeta(2^{-a}x)$
and the shell volumes, using the uniform bound on $\check\zeta$ for
$\ell=0$. Discrete Young's inequality now yields
\begin{equation}\label{cap}
 \Bnorm{B_{J,L}}\lesssim L^{1/s-1},\qquad
 \|B_{J,L}\|_{H^{d/2}_2}\lesssim L^{-1/2},
\end{equation}
where the second estimate is the case $s=2$ of the first, by the
norm equivalence following \eqref{cls}. Translation in the symbol
variable preserves both norms. We first choose $J$ so that the
translated supports are disjoint and contained in $V$. We then
sum the translates with the prescribed coefficients. Their disjoint
supports ensure the size bound, and \eqref{cap} makes both norms as
small as desired for sufficiently large $L$.
\end{proof}

We now prescribe phases so that different multipliers concentrate
the $L^2$ mass of the same function on disjoint sets. We also need
a version in which the prescribed phases come from dilations of one
symbol. This will be used in Proposition~\ref{extra}(iii).

\begin{lemma}\label{phas}
Suppose $V\subset U$ is nonempty and open, $c_0,\ldots,c_{N-1}\ge0$,
and $0<\varepsilon<1$. For each $1<s\le\infty$ there exist
$b_j\in C_c^\infty(V)$ with $\|b_j\|_\infty\le1$ and arbitrarily
small positive upper bounds on both norms in \eqref{cap}, and a
nonzero $f\in\Sch$ with $\supp\ft f\subset V$, such that
\begin{equation}\label{dir}
 \left\|\max_{0\le j<N} c_j|T_{b_j}f|\right\|_2^2
 \ge (1-\varepsilon)\sum_{j=0}^{N-1} c_j^2\|f\|_2^2 .
\end{equation}
Alternatively, the $b_j$ on $\supp\ft f$ can all be realized as
$b(t_j\cdot)$ for a single $b\in C_c^\infty(V)$ with the same norm
bounds and $t_j\in[1,2]$ arbitrarily close to one.
\end{lemma}

\begin{proof}
By the approximate identity property of the Fej\'er kernels
(see Grafakos \cite[Proposition~3.1.10]{Gra14}), we may choose $M$ so that
\begin{equation}\label{mass}
 Q_M(t):=M^{-1}\Big|\sum_{l=0}^{M-1}e^{2\pi i lt}\Big|^2,\qquad
 \int_{-1/(2N)}^{1/(2N)}Q_M(t)\,dt\ge1-\varepsilon .
\end{equation}
Inside a ball in $V$ we choose $M$ points $\xi_l=\xi_0+l\tau e_1$,
$0\le l<M$, with $\tau>0$. By Lemma~\ref{bump} we can prescribe
the value $e^{-2\pi i jl/N}$ for $b_j$ near $\xi_l$.
For the single-symbol assertion we choose $t_j$ successively, as
close to one as desired, so that all $t_j\xi_l$ are distinct and
belong to $V$. At each step only finitely many values are excluded
since $0\notin U$. Applying Lemma~\ref{bump} once more, we
obtain a single symbol $b$ with the prescribed values near $t_j\xi_l$.

We take $0<2\lambda<\tau$ so small that the balls $B(\xi_l,\lambda)$
lie in $V$ and in every required region of constancy. For the second
construction we use their inverse images under the dilations $t_j$. Recalling $\rho$ from \eqref{rho}, we define
\[
 f(x)=\rho(\lambda x)M^{-1/2}\sum_{l=0}^{M-1}e^{2\pi i\xi_l\cdot x}.
\]
The packets have disjoint Fourier supports, so
$\|f\|_2=\|\rho(\lambda\cdot)\|_2$. The prescribed phases imply that
$|T_{b_j}f(x)|^2=|\rho(\lambda x)|^2 Q_M(\tau x_1-j/N)$.
For every bounded measurable $1$-periodic function $P$,
\[
 \int_{\R^d}|\rho(\lambda x)|^2P(\tau x_1)\,dx
   =\|\rho(\lambda\cdot)\|_2^2\int_{\T}P.
\]
Indeed, after integrating in the other variables, we obtain a constant density
by periodizing in $\tau x_1$. Its Fourier coefficients at
nonzero integers vanish since the transform of $|\rho(\lambda\cdot)|^2$
is supported in $B(0,2\lambda)$ and $2\lambda<\tau$. We again use
uniqueness as in Grafakos \cite[Proposition~3.2.4]{Gra14}.
We apply this identity to $Q_M(\cdot-j/N)$ restricted to the
interval of radius $1/(2N)$ about $j/N$ modulo one. These intervals
have disjoint interiors. Summing their contributions with weights
$c_j^2$ and using \eqref{mass} proves \eqref{dir} for both constructions.
\end{proof}

\begin{proof}[Proof of \eqref{high} and \eqref{root}]
When $\alpha>d/2$ we can choose $1<u<2$ and $d/u<\beta<\alpha$.
Plancherel's theorem and \eqref{grad} bound the entries $a_{ik}$ in
\eqref{aik} uniformly. The upper bound in \eqref{high} follows from
Proposition~\ref{mat} with $w=C\one_{\{1,\ldots,N\}}$. For the lower
bound we rescale the symbols $m_\sigma$ in \eqref{four} by a common
constant.

For either class in \eqref{root}, Plancherel's theorem yields
$\|T^*_{\mathbf m} f\|_2^2\le\sum_i\|T_{m_i}f\|_2^2\le N\|f\|_2^2$.
Conversely, we use \eqref{dir} with $c_j=1$ for all $j$ and $V=U$.
Only the zeroth localization occurs for each $b_j$ by \eqref{bloc},
and $\|b_j\|_{H^\alpha_2}\le\|b_j\|_{H^{d/2}_2}$. Hence the prescribed
values require no rescaling. Letting $\varepsilon\downarrow0$,
we obtain the exact supremum in \eqref{root}.
\end{proof}

\subsection{Dilation counterexamples with and without derivative bounds}\label{ex}

To preserve all the Mikhlin estimates \eqref{mih}, we must control
the derivatives of the small cutoffs used in Lemma~\ref{bump}.
We first choose each cutoff and only then determine the depth of
the corresponding tree in Lemma~\ref{bin}. We subsequently examine
how much faster the local norms may decay if \eqref{mih} is omitted.

\begin{proof}[Proof of the dilation assertion of Theorem~\ref{crit}]
For each integer $b\ge1$ we choose, by Lemma~\ref{bump}, a real
$\chi_b\in C_c^\infty(U)$ equal to one near $\pm e_1$, with
$\|\chi_b\|_\infty\le1$ and $\|\chi_b\|_{H^{d/2}_2}\le2^{-b}/b$.
Once $\chi_b$ has been chosen, we take $n_b$ so large that
$A_b=b/\sqrt{n_b}$ satisfies
\begin{equation}\label{der}
 A_b\max_{|\nu|\le b}\sup_\xi|\xi|^{|\nu|}
                   |\partial^\nu\chi_b(\xi)|\le1 .
\end{equation}
We apply Lemma~\ref{bin} to $\chi_b$ with $n_b$ amplitudes equal
to $A_b$. The constant in \eqref{treeb} is independent of the radii
of the balls on which $\chi_b=1$. We separate successive frequency
intervals by gaps of at least $100$ and sum the resulting symbols
to obtain $m$.

The sum is locally finite and smooth. For each derivative order,
all but finitely many blocks satisfy \eqref{der}, which ensures
\eqref{mih}. By \eqref{treeb} the $b$th block yields a norm ratio
$\gtrsim b$. By \eqref{bloc} it has fewer than $2^{n_b+1}$ nonzero
local norms, each at most $A_b2^{-b}/b$. When we merge the blocks, the rank of
an entry can only increase, with ties ordered consistently.
The weights in \eqref{bb} decrease, so
\[
 \B(\omega)\le \sum_{b\ge1}\frac{A_b 2^{-b}}{b}
            \sum_{j\le 2^{n_b+1}}\frac1{j\sqrt{\log(2+j)}}
 \lesssim\sum_{b\ge1}\frac{A_b 2^{-b}}b\sqrt{n_b}<\infty.
\]
Here we first merge finitely many blocks and then use monotone
convergence for each rank. The separation in Lemma~\ref{bin} preserves
the lower bound for each block, so $D_m$ is unbounded on $L^2$.
\end{proof}

We now drop \eqref{mih}. For $q=2$ and $0\le\alpha\le d/2$, we compare
$\omega(k)$ in \eqref{om} with $\nu(k):=\|h_k[m]\|_\infty$.

\begin{proposition}\label{extra}
\begin{enumerate}
\item For every sequence $v(k)>0$ on $\Z$, there is a smooth $m$
with $\|m\|_\infty\le1$, $m(\xi)\to0$ as $|\xi|\to\infty$, and
$\omega(k)\le v(k)$ for all $k$, such that $D_m$ is unbounded on $L^2$.
\item One has
\begin{equation}\label{size}
 \sup_{\omega^*\le w,\,\nu^*\le w}\|D_m\|_{2\to2}
 \sim \|w\|_{\ell^2}.
\end{equation}
If $w\notin\ell^2$, one smooth symbol in the class has unbounded $D_m$.
\item There is an $m\in C_c(U)\cap H^{d/2}_2$ such that even
$\sup_{1\le t\le2}|T_{m(t\cdot)}f|$ is unbounded on $L^2$.
\end{enumerate}
\end{proposition}

\begin{proof}
For (i) and the lower bound in (ii) we partition a sequence of
increasing positive integers $h$ into successive finite groups.
In each group of length $N$ we use Lemma~\ref{phas} with $V=U$,
$\varepsilon=1/2$ and coefficients $c_h\ge0$ to be specified below.
With the resulting symbols $b_h$ we form
\[
 m(\xi)=\sum_h c_h b_h(2^{-h}\xi).
\]
By \eqref{bloc}, $h_k[m]=c_k b_k$ at the selected indices and vanishes
elsewhere. On $U$, $m(2^h\cdot)=c_h b_h$. Hence each group forces a
norm ratio at least $(\frac12\sum_{\mathrm{group}} c_h^2)^{1/2}$,
independently of the others.

In (i) the $b$th group consists of $2^{4b}$ coefficients equal to
$2^{-b}$. We require $c_h\|b_h\|_{H^{d/2}_2}\le v(h)$ at each
selected index. The amplitudes tend to zero, whereas the norm ratios
in \eqref{dir} tend to infinity. For (ii) we take $h=1,2,\ldots$,
$c_h=w_h$, and $\|b_h\|_{H^{d/2}_2}\le1$. Both rearrangements are
then bounded by $w$. Finite initial segments yield the lower bound
in \eqref{size}. If $w\notin\ell^2$, we choose groups with sums of
squares tending to infinity. In both cases the sum defining $m$ is
locally finite and vanishes near zero.

For the upper bound in \eqref{size} we choose $r\in\Z$ such that
$1\le|2^{-r}\xi|<2$ for $\xi\ne0$. Only terms with $k=j+r+O(1)$
occur in the partition at $2^j\xi$. Hence for almost every $\xi$,
$\sum_j|m(2^j\xi)|^2\lesssim\sum_k\nu(k)^2\le\|w\|_{\ell^2}^2$.
The upper bound follows by majorizing the supremum by the square
function and applying Plancherel's theorem.

For (iii) we choose disjoint open balls $V_b$ whose union has closure
in $U$. On each $V_b$ the single-symbol assertion of
Lemma~\ref{phas}, with $2^{4b}$ coefficients equal to one and
$\varepsilon=1/2$, supplies a symbol $m_b$ with
$\|m_b\|_{H^{d/2}_2}\le1$ and $\|m_b\|_\infty\le1$.
The series $m=\sum_{b\ge1}2^{-b}m_b$ converges uniformly and in
$H^{d/2}_2$. Each dilation in the test for $m_b$ maps the corresponding
frequency packets into $V_b$, where all other summands vanish.
By \eqref{dir} the norm ratios are $\gtrsim 2^b$, which proves (iii).
\end{proof}

The distinction between the first assertion of Proposition~\ref{extra}
and the example in Theorem~\ref{crit} is essential. If \eqref{mih}
holds, then for each integer $s>d/2$ the product rule on the fixed
annulus implies $\sup_k\|h_k[m]\|_{H^s_2}<\infty$.
For $d/2<\beta<s$ we take $\theta:=(s-\beta)/(s-\alpha)$.
H\"older's inequality on the Fourier side yields
\begin{equation*}
 \|h_k[m]\|_{H^\beta_2}
 \le \|h_k[m]\|_{H^\alpha_2}^{\theta}
       \|h_k[m]\|_{H^s_2}^{1-\theta}
 \lesssim_{m,s}\omega(k)^\theta .
\end{equation*}
Thus, for example, a bound $\omega(k)\le e^{-|k|}$ together with
\eqref{mih} implies $L^2$ boundedness of $M_m$ by Theorem~\ref{dil}.
The construction in Theorem~\ref{crit} preserves all the derivative
bounds by using many annuli of a given size.

\section{Dyadic dilations at the critical Besov index}\label{open}

For local $H^{d/2}_2$ control, even one annulus permits an unbounded
continuous maximum by Proposition~\ref{extra}(iii). For the smaller
space $B^{d/2}_{2,1}$ we ask how the dyadic maximum depends on the
number and sizes of the local norms. In the notation of \eqref{yn}
and \eqref{besn}, we write
\begin{equation}\label{lam}
 \lambda_m(k):=\|h_k[m]\|_{B^{d/2}_{2,1}},\qquad
 \cdil(w):=\sup_{\lambda_m^*\le w}\|D_m\|_{2\to2}.
\end{equation}

\begin{proposition}\label{last}
For $\cdil(w)$ as in \eqref{lam}, we have
\begin{equation}\label{gapb}
 \sup_{K\ge1}w_K\log(2K)\ \lesssim\ \cdil(w)\
 \lesssim\ \sum_{n\ge1}\frac{w_n}{n}.
\end{equation}
In particular, the sharp order for at most $K$ occupied annuli with
local norms at most one is $\log(2K)$.
\end{proposition}

\begin{proof}
For the upper bound we consider $R$ distinct dyadic dilations
$m_i=m(2^{j_i}\cdot)$. At each $k$ we assign distinct ranks
$r_{ik}\in\{1,\ldots,R\}$ to the local norms $\lambda_m(k+j_i)$
in \eqref{lam}, in decreasing order. We write
$\widetilde U_{ik}=U_{ik}/\lambda_m(k+j_i)$ for $U_{ik}$ in
\eqref{repr}, with value zero when the denominator vanishes.
Among the first $K$ ranks in any column, at most $K$ kernels are
nonzero and the shell sum of each is at most one. Thus the estimate
\eqref{col} applies with $a_{ik}=\one_{\{r_{ik}\le K\}}$ in
\eqref{rbd}. For every $1\le K\le R$ it yields
\[
 \int\sum_k\sum_{i:r_{ik}\le K}|\Delta_k g_i|\,|\widetilde U_{ik}|
 \lesssim\log(2K)\|g\|_2\|S f\|_2.
\]
We may truncate the majorant at $R$ and set $w_{R+1}=0$.
Since $\lambda_m(k+j_i)\le w_{r_{ik}}=\sum_{K=r_{ik}}^R(w_K-w_{K+1})$,
the constant $C_*$ in \eqref{form} is at most
\[
 C\sum_{K=1}^R (w_K-w_{K+1})\log(2K)
 \lesssim\sum_{n=1}^R w_n/n .
\]
As this estimate is uniform over finite sets of dilations, monotone
convergence proves the upper bound in \eqref{gapb}.

For the reverse estimate we combine the symbols $m_{z,\sigma}$ of
\eqref{zs} into one symbol
$m=\sum_{z,\sigma}m_{z,\sigma}(2^{-h(z,\sigma)}\cdot)$, with integer
shifts $h(z,\sigma)$ separated by more than $q_n+10$.
On $\supp\ft f_n$ from \eqref{four} the dilation $m(2^{h(z,\sigma)}\cdot)$
agrees with $m_{z,\sigma}$, since all other groups miss that support.
By \eqref{bloc}, the local norms are uniformly bounded and at most
$n4^n(2^{n+1}+1)^d\le\exp(C_d n)$ of them are nonzero.
For large $K$ we take $n=\lfloor(\log K)/C_d\rfloor$ and multiply
$m$ by $c w_K$ with $c$ sufficiently small. For $\widetilde m=cw_K m$
we have $\lambda_{\widetilde m}^*\le w$, and \eqref{zlb} yields a norm ratio
$\gtrsim w_K\log(2K)$. For bounded $K$ a single smooth cutoff in $U$
suffices. Taking the supremum over $K$ proves \eqref{gapb}.
\end{proof}

\smallskip
\noindent\emph{The unresolved decay rate.}
For $w_n=(\log(2+n))^{-\gamma}$, $\gamma\ge0$, the estimates
\eqref{gapb} imply $\cdil(w)<\infty$ for $\gamma>1$ and
$\cdil(w)=\infty$ for $\gamma<1$. At $\gamma=1$ the lower bound is
finite and the series on the right diverges. Does the condition
$\lambda_m^*(n)\le 1/\log(2+n)$ in \eqref{lam} imply a uniform $L^2$
bound for $D_m$? For the Sobolev norms above $d/2$, we could estimate
each frequency column by a maximal average of order strictly below two.
At the Besov endpoint the loss in the single-annulus estimate
\eqref{one} must also be taken into account.

\smallskip
\noindent\emph{Spectral multipliers.}
For estimates on closed manifolds we refer to Choi \cite{Cho15}.
Chen, Lin, Wu, and Yan \cite{CLWY26} studied spectral multipliers under
Gaussian heat kernel bounds involving a Doob transform. Our argument in
Section~\ref{mart} depends on the martingale structure and the
ratio of parent to child measures. To adapt it to spectral multipliers
one would need a substitute for the Euclidean identity \eqref{tent}.

\section*{Acknowledgements}
\phantomsection
\addcontentsline{toc}{section}{Acknowledgements}
This work is supported by the China Postdoctoral Science
Foundation (Grant No.~2026M793367).

\bigskip
\noindent\textbf{Competing interests.}
The authors declare no competing interests.

\bigskip
\noindent\textbf{Data availability.}
No datasets were generated or analyzed in this study.

\bigskip
\noindent\textbf{AI declaration.}
The authors used AI tools to assist with the preliminary investigation and manuscript revision. 

\pdfbookmark[1]{References}{refs}
\begingroup

\medskip
\mbox{}\\
Sheng-Chen Mao (\textit{Corresponding author})\\
School of Mathematics and Statistics \\
Lanzhou University \\
No. 222 Tianshui South Road \\
Lanzhou 730000, P.R. China \\
Email: maoshengchen@lzu.edu.cn \quad or \quad maosci@163.com

\mbox{}\\
Ye Zhang \\
SISSA  \\
via Bonomea, 265 \\
34136 Trieste, Italy \\
Email: yezhang@sissa.it \quad or \quad zhangye0217@gmail.com

\begin{thebibliography}{99}

\bibitem{AH96}
D.~R. Adams and L.~I. Hedberg,
\emph{Function Spaces and Potential Theory},
Grundlehren der mathematischen Wissenschaften, vol.~314,
Springer-Verlag, Berlin, 1996,
\href{https://doi.org/10.1007/978-3-662-03282-4}{\mbox{\texttt{doi:10.1007/978-3-662-03282-4}}}.

\bibitem{CWW85}
S.-Y.~A. Chang, J.~M. Wilson, and T.~H. Wolff,
\emph{Some weighted norm inequalities concerning the Schr\"odinger operators},
Comment. Math. Helv. \textbf{60} (1985), 217--246,
\href{https://doi.org/10.1007/BF02567411}{\mbox{\texttt{doi:10.1007/BF02567411}}}.

\bibitem{CLWY26}
P.~Chen, X.~Lin, L.~Wu, and L.~Yan,
\emph{On maximal functions generated by H\"ormander-type spectral multipliers},
J. Funct. Anal. \textbf{290} (2026), no.~2, 111238,
\href{https://doi.org/10.1016/j.jfa.2025.111238}{\mbox{\texttt{doi:10.1016/j.jfa.2025.111238}}}.

\bibitem{Cho15}
W.~Choi,
\emph{Maximal functions of multipliers on compact manifolds without boundary},
Commun. Pure Appl. Anal. \textbf{14} (2015), no.~5, 1885--1902,
\href{https://doi.org/10.3934/cpaa.2015.14.1885}{\mbox{\texttt{doi:10.3934/cpaa.2015.14.1885}}}.

\bibitem{CGHS05}
M.~Christ, L.~Grafakos, P.~Honz\'ik, and A.~Seeger,
\emph{Maximal functions associated with Fourier multipliers of \mikh{} type},
Math. Z. \textbf{249} (2005), no.~1, 223--240,
\href{https://doi.org/10.1007/s00209-004-0698-0}{\mbox{\texttt{doi:10.1007/s00209-004-0698-0}}}.

\bibitem{DT85}
H.~Dappa and W.~Trebels,
\emph{On maximal functions generated by Fourier multipliers},
Ark. Mat. \textbf{23} (1985), 241--259,
\href{https://doi.org/10.1007/BF02384428}{\mbox{\texttt{doi:10.1007/BF02384428}}}.

\bibitem{FS71}
C.~Fefferman and E.~M. Stein,
\emph{Some maximal inequalities},
Amer. J. Math. \textbf{93} (1971), no.~1, 107--115,
\href{https://doi.org/10.2307/2373450}{\mbox{\texttt{doi:10.2307/2373450}}}.

\bibitem{Gra14}
L.~Grafakos,
\emph{Classical Fourier Analysis}, 3rd ed.,
Graduate Texts in Mathematics, vol.~249,
Springer, New York, 2014,
\href{https://doi.org/10.1007/978-1-4939-1194-3}{\mbox{\texttt{doi:10.1007/978-1-4939-1194-3}}}.

\bibitem{GHS06}
L.~Grafakos, P.~Honz\'ik, and A.~Seeger,
\emph{On maximal functions for \mikh{} multipliers},
Adv. Math. \textbf{204} (2006), no.~2, 363--378,
\href{https://doi.org/10.1016/j.aim.2005.05.010}{\mbox{\texttt{doi:10.1016/j.aim.2005.05.010}}}.

\bibitem{Hon14}
P.~Honz\'ik,
\emph{Maximal Marcinkiewicz multipliers},
Ark. Mat. \textbf{52} (2014), no.~1, 135--147,
\href{https://doi.org/10.1007/s11512-013-0189-9}{\mbox{\texttt{doi:10.1007/s11512-013-0189-9}}}.

\bibitem{KKL26}
A.~Kamont, G.~A. Karagulyan, and M.~T. Lacey,
\emph{On maximal Fourier multipliers over dyadic blocks},
preprint (2026), \href{https://arxiv.org/abs/2612.22207}{\texttt{arXiv:2612.22207}}.

\bibitem{Kar07}
G.~A. Karagulyan,
\emph{On unboundedness of maximal operators for directional Hilbert transforms},
Proc. Amer. Math. Soc. \textbf{135} (2007), no.~10, 3133--3141,
\href{https://doi.org/10.1090/S0002-9939-07-08731-X}{\mbox{\texttt{doi:10.1090/S0002-9939-07-08731-X}}}.

\bibitem{KLN25}
G.~A. Karagulyan, M.~T. Lacey, and Kh.~V. Navoyan,
\emph{On maximal Calder\'on--Zygmund operators and Weyl multipliers},
Sb. Math. \textbf{216} (2025), no.~10, 1375--1392,
\href{https://doi.org/10.4213/sm10277e}{\mbox{\texttt{doi:10.4213/sm10277e}}}.

\bibitem{LMP19}
I.~{\L}aba, A.~Marinelli, and M.~Pramanik,
\emph{On the maximal directional Hilbert transform},
Anal. Math. \textbf{45} (2019), no.~3, 535--568,
\href{https://doi.org/10.1007/s10476-019-0821-4}{\mbox{\texttt{doi:10.1007/s10476-019-0821-4}}}.

\bibitem{LRS14}
S.~Lee, K.~M. Rogers, and A.~Seeger,
\emph{Square functions and maximal operators associated with radial Fourier multipliers},
in \emph{Advances in Analysis: The Legacy of Elias M. Stein},
Princeton University Press, Princeton, NJ, 2014, 273--302,
\href{https://doi.org/10.23943/princeton/9780691159416.003.0012}{\texttt{doi:10.23943/princeton/9780691159416.003.0012}}.

\bibitem{LS23}
J.~B. Lee and J.~Seo,
\emph{Maximal operators associated with Fourier multipliers and applications},
J. Funct. Anal. \textbf{284} (2023), no.~8, 109857,
\href{https://doi.org/10.1016/j.jfa.2023.109857}{\mbox{\texttt{doi:10.1016/j.jfa.2023.109857}}}.

\bibitem{LS26}
J.~B. Lee and J.~Seo,
\emph{Maximal operators given by Fourier multipliers with dilation of fractional dimensions},
J. Funct. Anal. \textbf{290} (2026), no.~4, 111263,
\href{https://doi.org/10.1016/j.jfa.2025.111263}{\mbox{\texttt{doi:10.1016/j.jfa.2025.111263}}}.

\bibitem{ST18}
H.~Saito and H.~Tanaka,
\emph{The Fefferman--Stein type inequalities for strong and directional maximal operators in the plane},
Canad. Math. Bull. \textbf{61} (2018), no.~1, 191--200,
\href{https://doi.org/10.4153/CMB-2017-024-x}{\mbox{\texttt{doi:10.4153/CMB-2017-024-x}}}.


\end{thebibliography}
\end{document}